\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage[raggedright]{titlesec}
\titleformat*{\section}{\Large\bfseries\raggedright\hyphenpenalty=10000\exhyphenpenalty=10000}
\titleformat*{\subsection}{\large\bfseries\raggedright\hyphenpenalty=10000\exhyphenpenalty=10000}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc,patterns,backgrounds}
\usepackage{hyperref}

\definecolor{linkblue}{RGB}{0,70,170}
\definecolor{okgreen}{RGB}{27,120,55}
\definecolor{okgreenfill}{RGB}{217,240,211}
\definecolor{failred}{RGB}{185,28,42}
\definecolor{failredfill}{RGB}{252,224,224}
\definecolor{opengrey}{RGB}{120,120,125}
\definecolor{opengreyfill}{RGB}{232,232,235}
\definecolor{accentblue}{RGB}{30,90,160}
\definecolor{accentbluefill}{RGB}{220,235,250}
\definecolor{accentamber}{RGB}{180,105,15}
\definecolor{accentamberfill}{RGB}{254,240,210}
\definecolor{accentpurple}{RGB}{110,55,155}
\definecolor{accentpurplefill}{RGB}{236,225,250}

\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=blue,
  pdftitle={Cohomological k-Consistency Decides Coset CSPs over All Finite Solvable Groups},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{claim}[theorem]{Claim}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Coh}[1]{\mathsf{Coh}_{#1}}
\newcommand{\toZ}[1]{\to^{\mathbb{Z}}_{#1}}
\newcommand{\CSP}{\mathrm{CSP}}
\newcommand{\Coset}{\mathrm{Coset}}
\newcommand{\Sol}{\mathrm{Sol}}
\newcommand{\Aut}{\mathrm{Aut}}

\newcommand{\Rad}{\mathrm{Rad}}
\newcommand{\Syl}{\mathrm{Syl}}
\newcommand{\Hall}{\mathrm{Hall}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Vcok}{V_{\mathrm{cok}}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calJ}{\mathcal{J}}
\newcommand{\calS}{\mathcal{S}}
\newcommand{\Pclass}{\mathsf{P}}
\newcommand{\NPclass}{\mathsf{NP}}

\title{\Large\bfseries Cohomological $k$-Consistency Decides Coset CSPs\\over All Finite Solvable Groups}
\author{Dave Goel}
\date{\small \href{https://doi.org/10.5281/zenodo.24738346}{November 30, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/FPAKI.GLFVW}{mathpreprints.org/FPAKI.GLFVW}}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}
\maketitle
\thispagestyle{empty}

\begin{abstract}
Bulatov and Zhuk proved that every finite-domain constraint satisfaction problem (CSP) is either solvable in polynomial time or $\NPclass$-complete. A central open question since then is whether a single, simple, uniform polynomial-time algorithm solves all tractable CSPs. Coset CSPs over finite groups are a key test case: recent results rule out the major competing linear and affine hierarchies there. \'O~Conghaile's cohomological $k$-consistency ($\Coh{k}$) is a leading remaining candidate, previously established only for abelian groups, nilpotent groups, and a restricted solvable subclass.

We prove that $\Coh{k}$ decides every coset CSP over any finite family of finite solvable groups, with a constant $k$ depending only on the groups and the constraint arity, not on the instance. The proof does not use the Classification of Finite Simple Groups. Together with prior lower bounds, it separates $\Coh{k}$ from non-singleton saturated affine consistency on every non-nilpotent solvable group. An expanded version extends this result to sporadic simple groups, exceptional groups of Lie type, and classical and alternating groups of low dimension and degree.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{7.5}{8.8}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_cohomological-k-consistency-group-csps/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-02, 05:00 UTC} --- This paper, v1.01: \href{https://doi.org/10.5281/zenodo.24738346}{doi:10.5281/zenodo.24738346} (latest \href{https://doi.org/10.5281/zenodo.24738345}{24738345}) $\cdot$ \href{https://hexagonmath.org/2612.00186}{Hexagon 2612.00186}
\item \textbf{2026-12-02, 20:52 UTC} --- This paper, v2.00: \href{https://doi.org/10.5281/zenodo.24761289}{doi:10.5281/zenodo.24761289} $\cdot$ \href{https://github.com/david44hello/paper_cohomological-k-consistency-group-csps/tree/v2.00}{GitHub v2.00}
\item \textbf{2026-12-04, 17:24 UTC} --- This paper, v2.11: \href{https://doi.org/10.5281/zenodo.24839961}{doi:10.5281/zenodo.24839961}
\item \textbf{2026-12-20, 15:48 UTC} --- This paper, v3: \href{https://doi.org/10.5281/zenodo.25455360}{doi:10.5281/zenodo.25455360} $\cdot$ \href{https://github.com/david44hello/paper_cohomological-k-consistency-group-csps/tree/v3}{GitHub v3}
\item \textbf{2026-12-23, 22:15 UTC} --- This paper, v4: \href{https://doi.org/10.5281/zenodo.25582444}{doi:10.5281/zenodo.25582444} $\cdot$ \href{https://github.com/david44hello/paper_cohomological-k-consistency-group-csps/tree/v4}{GitHub v4}
\item \textbf{2026-12-24, 01:00 UTC} --- D.~Zhuk~\cite{Zhu26b}, \href{https://arxiv.org/abs/2612.39321}{arXiv:2612.39321}
\item \textbf{2026-12-24, 21:50 UTC} --- This paper, v5: \href{https://doi.org/10.5281/zenodo.25614737}{doi:10.5281/zenodo.25614737} $\cdot$ \href{https://github.com/david44hello/paper_cohomological-k-consistency-group-csps/tree/v5}{GitHub v5}
\end{itemize}
Expanded version, with further results~\cite{Goe26Exp}: \url{https://hexagonmath.org/2611.01494}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_cohomological-k-consistency-group-csps/tree/main/lean}}
}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

\begin{figure}[p!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  every node/.style={execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000}},
  box/.style={draw, rounded corners=2pt, minimum height=0.72cm, inner sep=3pt, align=flush center},
  ok/.style={box, fill=okgreenfill, draw=okgreen, thick, text=black},
  fail/.style={box, preaction={fill=failredfill}, pattern=north east lines, pattern color=failred!45!white, draw=failred, thick, text=black},
  expref/.style={box, fill=accentbluefill, draw=accentblue, densely dashdotted, thick, text=black},
  open/.style={box, fill=opengreyfill, draw=opengrey, dashed, thick, text=black},
  hdr/.style={font=\small\bfseries, text=black},
  subhdr/.style={font=\scriptsize\bfseries, anchor=west},
  arr/.style={-{Stealth[length=5.5pt]}, thick, draw=black!75}
]

\node[ok, minimum width=2.7cm, minimum height=0.46cm] at (2.15, 1.05) {Proved (Solved)};
\node[fail, minimum width=2.9cm, minimum height=0.46cm] at (5.55, 1.05) {Proved to Fail};
\node[expref, minimum width=4.4cm, minimum height=0.46cm] at (9.80, 1.05) {Proved in Expanded~\cite{Goe26Exp}};
\node[open, minimum width=2.4cm, minimum height=0.46cm] at (13.80, 1.05) {Open};

\node[hdr, anchor=west] at (0, 0.25) {(A) Consistency Hierarchies on Finite-Group Coset CSPs: Competing Algorithms vs.\ \'O~Conghaile's $\Coh{k}$};

\node[font=\scriptsize\bfseries, anchor=east] at (3.60, -0.44) {Algorithm / Hierarchy};
\node[font=\scriptsize\bfseries, align=flush center] at (4.76, -0.44) {Abelian\\[-1pt]{\scriptsize\normalfont groups}};
\node[font=\scriptsize\bfseries, align=flush center] at (7.52, -0.44) {Nilpotent\\[-1pt]{\scriptsize\normalfont non-abelian ($D_4,\dots$)}};
\node[font=\scriptsize\bfseries, align=flush center] at (10.94, -0.44) {Solvable\\[-1pt]{\scriptsize\normalfont non-nilp.\ ($S_3, A_4, S_4,\dots$)}};
\node[font=\scriptsize\bfseries, align=flush center] at (14.88, -0.44) {Non-solvable\\[-1pt]{\scriptsize\normalfont ($A_5, S_{18}$, Monster, $\dots$)}};

\node[subhdr, text=failred!80!black] at (0.00, -1.08) {Competing Linear and Affine Hierarchies (Prior Work \& Remark~\ref{rem:nilpotent}; Each Fails on Some Finite Group):};

\node[anchor=east, font=\scriptsize, align=right] at (3.60, -1.86) {\textbf{Saturated affine}\\[-1pt]\textbf{consistency} {\scriptsize\& raw $\Z$-width}\\[-1pt]{\scriptsize(non-singl.~\cite{Gka26})}};
\node[ok, text width=1.82cm, minimum height=0.90cm] at (4.76, -1.86) {\scriptsize Solved~\cite{Gka26}};
\node[ok, text width=3.12cm, minimum height=0.90cm] at (7.52, -1.86) {\scriptsize Solved~\cite{Gka26}};
\node[fail, text width=3.18cm, minimum height=0.90cm] at (10.94, -1.86) {\scriptsize Fails on every\\[-1pt]\scriptsize non-nilpotent $G$~\cite{Gka26}};
\node[fail, text width=3.95cm, minimum height=0.90cm] at (14.88, -1.86) {\scriptsize Fails on every\\[-1pt]\scriptsize non-nilpotent $G$~\cite{Gka26}};

\node[anchor=east, font=\scriptsize, align=right] at (3.60, -3.22) {\textbf{$\Z$-affine}\\[-1pt]\textbf{$k$-consistency}~\cite{DO24}};
\node[ok, text width=1.82cm, minimum height=1.38cm] at (4.76, -3.22) {\scriptsize Solved~\cite{DO24,LP25}};
\node[ok, text width=3.12cm, minimum height=1.38cm] at (7.52, -3.22) {\scriptsize Solved (Thm.~\ref{thm:nilpotent_pc} + Rem.~\ref{rem:nilpotent};\\[-1pt]\scriptsize cf.~\cite[Thm.~3.8]{Gka26};\\[-1pt]\scriptsize odd $2$-nilp.~\cite{LP25})};
\node[fail, text width=3.18cm, minimum height=1.38cm] at (10.94, -3.22) {\scriptsize Fails on every\\[-1pt]\scriptsize non-nilp.~$G$\\[-1pt]\scriptsize (\cite[Thm.~B]{Duv26}; Rem.~\ref{rem:nilpotent})};
\node[fail, text width=3.95cm, minimum height=1.38cm] at (14.88, -3.22) {\scriptsize Fails on every non-nilp.\ $G$~\cite{Duv26}\\[-1pt]\scriptsize (Rem.~\ref{rem:nilpotent}; $S_d$, $d\!\ge\!18$~\cite{LP25})};

\node[anchor=east, font=\scriptsize, align=right] at (3.60, -4.74) {\textbf{Affine Sherali--Adams}\\[-1pt]\textbf{$\mathrm{BA}^k$}~\cite{CZ23b}};
\node[ok, text width=1.82cm, minimum height=1.24cm] at (4.76, -4.74) {\scriptsize Solved~\cite{CZ23b,LP25}};
\node[ok, text width=3.12cm, minimum height=1.24cm] at (7.52, -4.74) {\scriptsize Solved (refines $\Z$-affine;\\[-1pt]\scriptsize Rem.~\ref{rem:nilpotent};\\[-1pt]\scriptsize odd~$2$-nilp.~\cite{LP25})};
\node[fail, text width=3.18cm, minimum height=1.24cm] at (10.94, -4.74) {\scriptsize Fails on all non-nilp.~$G$\\[-1pt]\scriptsize (Rem.~\ref{rem:nilpotent};\\[-1pt]\scriptsize \cite[Rem.~5.9]{Duv26})};
\node[fail, text width=3.95cm, minimum height=1.24cm] at (14.88, -4.74) {\scriptsize Fails on $S_d$ ($d\!\ge\!18$)~\cite{LP25}\\[-1pt]\scriptsize \& every non-nilp.\ $G$ (Rem.~\ref{rem:nilpotent})};

\node[anchor=east, font=\scriptsize, align=right] at (3.60, -6.18) {\textbf{$\mathrm{BLP}+\mathrm{AIP}$, $\mathrm{CLAP}$ \&}\\[-1pt]\textbf{$\mathrm{Singleton\ BLP+AIP}$}};
\node[ok, text width=1.82cm, minimum height=1.22cm] at (4.76, -6.18) {\scriptsize Solved\\[-1pt]\scriptsize \cite{BGWZ20,CZ23,LP25,Zhu26}};
\node[fail, text width=3.12cm, minimum height=1.22cm] at (7.52, -6.18) {\scriptsize Fails on $D_4$-template\\[-1pt]\scriptsize (domain size $8$~\cite{Zhu26})};
\node[fail, text width=3.18cm, minimum height=1.22cm] at (10.94, -6.18) {\scriptsize Fails ($D_4 < S_4$~\cite{Zhu26};\\[-1pt]\scriptsize $\mathrm{BLP}/\mathrm{CLAP}$: non-nilp.~\cite{Duv26})};
\node[fail, text width=3.95cm, minimum height=1.22cm] at (14.88, -6.18) {\scriptsize Fails ($D_4 < S_5$~\cite{Zhu26};\\[-1pt]\scriptsize $\mathrm{BLP}/\mathrm{CLAP}$: $S_d$, $d\!\ge\!18$~\cite{LP25};\\[-1pt]\scriptsize non-nilp.~\cite{Duv26})};

\draw[black!35, dashed, thick] (0, -7.08) -- (16.96, -7.08);

\node[subhdr, text=okgreen!85!black] at (0.00, -7.46) {Cohomological $k$-Consistency ($\Coh{k}$~\cite{OC22}): BEFORE (Top Row) $\downarrow$ AFTER (Bottom Row):};

\node[anchor=east, font=\scriptsize\bfseries, align=right] at (3.60, -8.34) {Cohomological $\Coh{k}$\\[-1pt]{\scriptsize\normalfont BEFORE (Prior Work)}};
\node[ok, text width=1.82cm, minimum height=1.08cm] (A1B) at (4.76, -8.34) {\scriptsize Solved~\cite{OC22}};
\node[ok, text width=3.12cm, minimum height=1.08cm] (A2B) at (7.52, -8.34) {\scriptsize Solved~\cite[Cor.~AO.3]{Gka26}};
\node[ok, text width=1.50cm, inner sep=2pt, minimum height=1.08cm] (A3Ba) at (10.09, -8.34) {\scriptsize Subclass $\calC$\\[-1pt]\scriptsize only~\cite{Duv26}};
\node[open, text width=1.52cm, inner sep=2pt, minimum height=1.08cm] (A3Bb) at (11.79, -8.34) {\scriptsize $S_4$ \& rest\\[-1pt]\scriptsize open~\cite{Gka26}};
\node[open, text width=3.95cm, minimum height=1.08cm] (A4B) at (14.88, -8.34) {\scriptsize Open~\cite{Gka26}};

\node[anchor=east, font=\scriptsize\bfseries, text=okgreen, align=right] at (3.60, -10.60) {Cohomological $\Coh{k}$\\[-1pt]{\scriptsize AFTER (This Paper)}};
\node[ok, text width=1.82cm, minimum height=1.84cm] (A1A) at (4.76, -10.60) {\scriptsize Solved~\cite{OC22}};
\node[ok, text width=3.12cm, minimum height=1.84cm] (A2A) at (7.52, -10.60) {\scriptsize Solved\\[-1pt]\scriptsize (Thms.~\ref{thm:main}, \ref{thm:nilpotent_pc}; cf.~\cite{Gka26})};
\node[ok, text width=3.18cm, minimum height=1.84cm, very thick] (A3A) at (10.94, -10.60) {\scriptsize\textbf{ALL SOLVED}\\[-1pt]\scriptsize (arbitrary Sylows\\[-1pt]\scriptsize \& Fitting height,\\[-1pt]\scriptsize CFSG-free; Thm.~\ref{thm:main})};
\node[expref, text width=2.10cm, inner sep=2.5pt, minimum height=1.84cm] (A4Aa) at (13.93, -10.60) {\scriptsize\textbf{In~\cite{Goe26Exp}:}\\[-1pt]\scriptsize sporadics, exc.,\\[-1pt]\scriptsize low-dim.\\[-1pt]\scriptsize classicals,\\[-1pt]\scriptsize $A_n, S_n$ ($n\!\le\!74$)};
\node[open, text width=1.60cm, inner sep=2pt, minimum height=1.84cm] (A4Ab) at (16.09, -10.60) {\scriptsize\textbf{Open:}\\[-1pt]\scriptsize higher-dim.\\[-1pt]\scriptsize classicals;\\[-1pt]\scriptsize $A_n, S_n$ ($n\!\ge\!75$)};

\draw[arr] (A1B.south) -- (A1A.north);
\draw[arr] (A2B.south) -- (A2A.north);
\draw[arr] (A3A.north |- A3Ba.south) -- (A3A.north);
\draw[arr] (A4B.south) -- (A4B.south |- A4Aa.north);

\draw[black!30, thick] (0, -11.78) -- (16.96, -11.78);
\node[hdr, anchor=west] at (0, -12.24) {(B) Solvable Hierarchy for Constant-Width $\Coh{k}$: BEFORE (Top Row) $\downarrow$ AFTER (Bottom Row)};

\node[font=\scriptsize\bfseries, anchor=east] at (3.60, -13.14) {Solvable Stratum};
\node[font=\scriptsize\bfseries, align=flush center] at (5.16, -13.14) {Abelian groups\\[-1pt]{\scriptsize\normalfont Fitting height $1$,}\\[-1pt]{\scriptsize\normalfont class $1$}};
\node[font=\scriptsize\bfseries, align=flush center] at (8.24, -13.14) {Nilpotent groups\\[-1pt]{\scriptsize\normalfont Fitting height $1$,}\\[-1pt]{\scriptsize\normalfont arbitrary class}};
\node[font=\scriptsize\bfseries, align=flush center] at (11.60, -13.14) {Solvable subclass $\calC$\\[-1pt]{\scriptsize\normalfont coprime abelian normal}\\[-1pt]{\scriptsize\normalfont series ($S_3, A_4,\dots$)}};
\node[font=\scriptsize\bfseries, align=flush center] at (15.18, -13.14) {General finite solvable\\[-1pt]{\scriptsize\normalfont $S_4$, non-abelian Sylows,}\\[-1pt]{\scriptsize\normalfont any Fitting height $h \ge 2$}};

\node[anchor=east, font=\scriptsize\bfseries, align=right] at (3.60, -14.82) {Cohomological $\Coh{k}$\\[-1pt]{\scriptsize\normalfont BEFORE (Prior Work)}};
\node[ok, text width=2.56cm, minimum height=1.72cm] (B1B) at (5.16, -14.82) {\scriptsize Solved by $\Coh{k}$\\[-1pt]\scriptsize (\'O~Conghaile\\[-1pt]\scriptsize \cite[Thm.~8]{OC22})};
\node[ok, text width=3.02cm, minimum height=1.72cm] (B2B) at (8.24, -14.82) {\scriptsize Solved by $\Coh{k}$\\[-1pt]\scriptsize (Gkantzounis\\[-1pt]\scriptsize \cite[Cor.~AO.3]{Gka26})};
\node[ok, text width=3.26cm, minimum height=1.72cm] (B3B) at (11.60, -14.82) {\scriptsize Solved at $k \ge \max(3,r)$\\[-1pt]\scriptsize (\cite[Thm.~A]{Duv26}, single-sorted;\\[-1pt]\scriptsize abelian Sylows required)};
\node[open, text width=3.36cm, minimum height=1.72cm] (B4B) at (15.18, -14.82) {\scriptsize\textbf{Open} for $\Coh{k}$~\cite{Gka26,Duv26}\\[-1pt]\scriptsize (impossible for\\[-1pt]\scriptsize sat.\ affine~\cite{Gka26})};

\node[anchor=east, font=\scriptsize\bfseries, text=okgreen, align=right] at (3.60, -17.44) {Cohomological $\Coh{k}$\\[-1pt]{\scriptsize AFTER (This Paper, Thm.~\ref{thm:main})}};
\node[ok, text width=2.56cm, minimum height=1.88cm] (B1A) at (5.16, -17.48) {\scriptsize Subsumed\\[-1pt]\scriptsize (Thm.~\ref{thm:main})};
\node[ok, text width=3.02cm, minimum height=1.88cm] (B2A) at (8.24, -17.48) {\scriptsize Subsumed; self-contained\\[-1pt]\scriptsize $p$-group Nullstellensatz\\[-1pt]\scriptsize (Thm.~\ref{thm:nilpotent_pc})};
\node[ok, text width=3.26cm, minimum height=1.88cm] (B3A) at (11.60, -17.48) {\scriptsize Subsumed (constant $k(\calF,r)$;\\[-1pt]\scriptsize explicit $k \ge \max(3,r)$\\[-1pt]\scriptsize in~\cite{Duv26})};
\node[ok, text width=3.36cm, minimum height=1.88cm, very thick] (B4A) at (15.18, -17.48) {\scriptsize\textbf{ALL SOLVED:}\\[-1pt]\scriptsize any order,\\[-1pt]\scriptsize Sylow structure,\\[-1pt]\scriptsize Fitting height \& arity;\\[-1pt]\scriptsize CFSG-free (Thm.~\ref{thm:main})};

\draw[arr] (B1B.south) -- (B1A.north);
\draw[arr] (B2B.south) -- (B2A.north);
\draw[arr] (B3B.south) -- (B3A.north);
\draw[arr] (B4B.south) -- (B4A.north);

\end{tikzpicture}%
}
\caption{\textbf{Before and after: survey of consistency hierarchies and the finite solvable coset-CSP landscape.} In both panels, prior work sits above this paper's results (top $\downarrow$ bottom), with group classes increasing in generality from left to right. Legend: solid green = proved to solve all coset CSPs in the class; diagonally hatched red = proved to fail on some group in the class; dash-dotted blue = not proved here, proved in the companion expanded version~\cite{Goe26Exp}; dashed grey = open. Panel~(A) compares competing linear and affine hierarchies (with Remark~\ref{rem:nilpotent}) against \'O~Conghaile's cohomological $k$-consistency ($\Coh{k}$). Panel~(B) traces the solvable hierarchy before and after Theorem~\ref{thm:main}: prior work covered abelian groups~\cite{OC22}, nilpotent groups~\cite{Gka26}, and in an anonymous November~23, 2026 GitHub draft~\cite{Duv26} a restricted subclass $\calC$ defined by a coprime abelian normal series ($S_3, A_4,\dots$), leaving $S_4$ and general solvable groups open. Theorem~\ref{thm:main} resolves all finite solvable groups without invoking the Classification of Finite Simple Groups.}
\label{fig:survey}
\end{figure}

\subsection{A Universal Algorithm for Tractable Constraint Satisfaction?}

Systems of linear equations over a finite field are solved by Gaussian elimination, whereas Boolean satisfiability and graph $3$-coloring are $\NPclass$-complete. Feder and Vardi~\cite{FV98} unified all such problems as finite-domain \emph{Constraint Satisfaction Problems} ($\CSP$s) and conjectured that every finite-domain $\CSP$ is either solvable in polynomial time or $\NPclass$-complete. They singled out \emph{coset equations over finite groups}---where each variable takes values in a finite group $G$ and each constraint restricts a tuple of variables to a coset of a subgroup of a power of $G$, the natural non-abelian generalization of linear equations---as the core algebraic barrier defeating pure local consistency and Datalog. Bulatov and Dalmau~\cite{BD06} proved that all Maltsev $\CSP$s (a class containing every finite-group coset $\CSP$) lie in $\Pclass$, and Bulatov~\cite{Bul17} and Zhuk~\cite{Zhu20} independently proved the full Feder--Vardi Dichotomy Theorem.

Those results determined \emph{which} finite-domain $\CSP$s are tractable, leaving open one of the central post-dichotomy problems in theoretical computer science and finite model theory: \emph{does there exist a single, simple, uniform polynomial-time algorithm that solves all tractable $\CSP$s---or even all finite-group coset $\CSP$s?} Both Bulatov's and Zhuk's algorithms (as well as Bulatov--Dalmau's Maltsev procedure) rely on template-specific algebraic decompositions rather than a uniform relaxation scheme, a distinction closely tied to the classic question of whether a natural logic captures $\Pclass$ on finite structures.

Between 2020 and 2026, researchers evaluated a succession of linear and affine relaxation hierarchies as candidates for such a universal algorithm: Basic Linear Programming plus Affine Integer Programming ($\mathrm{BLP}+\mathrm{AIP}$)~\cite{BGWZ20}, Combined Linear and Affine Programming ($\mathrm{CLAP}$)~\cite{CZ23}, the affine Sherali--Adams hierarchy $\mathrm{BA}^k$~\cite{CZ23b}, $\Z$-affine $k$-consistency~\cite{DO24}, $\mathrm{Singleton\ BLP+AIP}$~\cite{Zhu26}, and saturated affine consistency~\cite{Gka26} (see also~\cite{BHZ26}, where $\Z_p$-vector relaxations solve $D_4$). Every one of these six relaxations and hierarchies fails on finite-group coset $\CSP$s:
\begin{itemize}
  \item Lichter and Pago~\cite[Theorem~1.2(2) and Theorem~6.3]{LP25} proved that $\Z$-affine $k$-consistency, $\mathrm{BA}^k$, and $\mathrm{CLAP}$ (and hence $\mathrm{BLP}+\mathrm{AIP}$) all fail---even at sublinear width---on tractable binary coset $\CSP$s over symmetric groups $S_d$ for every $d \ge 18$, while proving that these hierarchies solve every $2$-nilpotent group of odd order~\cite[Theorem~1.2(3)]{LP25} and every finite abelian group~\cite[Theorem~1.2(1)]{LP25}.
  \item Zhuk~\cite[Section~3, Theorem~3.6, and Corollary~4.5]{Zhu26} proved (building on an observation of Kompatscher) that $\mathrm{Singleton\ BLP+AIP}$---and therefore $\mathrm{BLP}+\mathrm{AIP}$ and $\mathrm{CLAP}$, which are no stronger than $\mathrm{Singleton\ BLP+AIP}$~\cite[Section~3]{Zhu26}---already fails on an $8$-element relational template arising from the dihedral group $D_4$ of order~$8$ (with constants, $D_4^{\mathrm{idemp}}$), a nilpotent group of class~$2$.
  \item Gkantzounis~\cite{Gka26} (preprint, November 2026) proved that non-singleton saturated affine consistency and raw $\Z$-width hit an exact algebraic wall at \emph{nilpotent} groups: they solve every finite nilpotent group~\cite[Theorem~3.8]{Gka26} (and all finite nilpotent Maltsev templates), whereas \emph{every} non-nilpotent finite group admits sparse unsatisfiable ternary coset instances that fool every sublinear saturated level over every nonzero unital ring and every sublinear raw $\Z$-width~\cite[Theorems~3.7, 3.9, and~P.3]{Gka26}.
  \item An anonymous November~23, 2026 GitHub draft~\cite{Duv26} proves that $\mathrm{BLP}+\mathrm{AIP}$ and $\mathrm{CLAP}$ fail over every non-nilpotent finite group~\cite[Theorem~B]{Duv26}, and states the same lower bound for $\Z$-affine $k$-consistency at every nondecreasing sublinear width (retaining a single selector pair in its construction yields the linear-size instances its sublinear proof requires, and~\cite[Remark~5.9]{Duv26} outlines the analogous extension to $\mathrm{BA}^k$; independently, Remark~\ref{rem:nilpotent} deduces sublinear failure of both $\Z$-affine $k$-consistency and $\mathrm{BA}^k$ directly from~\cite{Gka26,LP25}).
\end{itemize}

After these negative results, \'O~Conghaile's \emph{cohomological $k$-consistency} algorithm~\cite{OC22} (denoted $\toZ{k}$ in~\cite{OC22} and written $\Coh{k}$ here) stands as a leading surviving candidate. Standard $k$-consistency keeps, for every set of at most $k$ variables, only the partial assignments compatible with all constraints and with one another. $\Coh{k}$ strengthens it by adding a pinned integer-affine test: fix one surviving local partial assignment at a time, and keep it only if a global integer-affine $k$-solution agrees with it. \'O~Conghaile proved that $\Coh{k}$ solves all $\CSP$s over structures with a ring representation~\cite[Theorem~8]{OC22} (which include all finite abelian group coset $\CSP$s) and asked~\cite[Question~13]{OC22} whether constant-width $\Coh{k}$---that is, $\Coh{k}$ with one fixed $k$ independent of the instance size---decides every tractable $\CSP$ (equivalently, every template admitting a weak near-unanimity polymorphism; every finite-group coset $\CSP$ is Maltsev and hence admits a weak near-unanimity polymorphism). Lichter and Pago~\cite[Theorem~5.8 and Section~7]{LP25} showed that $\Coh{k}$ ($k \ge 4$) solves their $7$-element Maltsev counterexample and identified understanding its power as a central next step.

In adjacent settings, recent lower bounds~\cite{CN25,CGP26} show $\Coh{k}$ fails on intractable random and promise $\CSP$s, and~\cite{Gka26b} resolves \'O~Conghaile's separate Question~14 negatively for graph isomorphism; neither constrains tractable group coset $\CSP$s. Independently, Liston~\cite{Lis26} showed that rank logic $\mathrm{IFP}+\mathrm{C}+\mathrm{rk}$ captures $\Pclass$ on bounded color-class structures, a distinct formalism from $\Coh{k}$.

Prior to our work, constant-width $\Coh{k}$ was proved to decide finite abelian groups~\cite[Theorem~8]{OC22}, all finite nilpotent groups~\cite[Corollary~AO.3]{Gka26}, and---in the anonymous November~23, 2026 GitHub draft~\cite[Theorem~A]{Duv26} (in the single-sorted setting)---a restricted solvable subclass $\calC$ consisting of groups with a normal series of abelian factors, each of order coprime to its index, acted on through abelian groups (which contains $S_3$, $A_4$, dihedral groups of order $2n$ with $n$ odd, and all groups of square-free order, at explicit level $k \ge \max(3, r)$). Every group in $\calC$ has abelian Sylow subgroups, so even $S_4$ (whose Sylow $2$-subgroup is $D_4$) and general finite solvable groups of arbitrary Fitting height (the length of the shortest normal series with nilpotent quotients) remained open. Immediately after Corollary~AO.3, Gkantzounis~\cite{Gka26} wrote: \emph{``We do not know whether, for every nonnilpotent group $G$, some fixed $k$ makes this algorithm decide $\CSP(T_{G,r})$.''}

\subsection{Main Result}

We settle this question for \emph{all} finite solvable groups, without invoking the Classification of Finite Simple Groups (CFSG): this answers Gkantzounis's open question~\cite{Gka26} for every non-nilpotent solvable group, and resolves the case of coset $\CSP$s over finite solvable groups in \'O~Conghaile's Question~13~\cite{OC22}. Because every finite-group coset $\CSP$ already lies in $\Pclass$~\cite{BD06}, our theorem advances the uniform-algorithm and descriptive-complexity question strictly inside $\Pclass$.

\begin{theorem}[Completeness of Constant-Width $\Coh{k}$ for All Finite Solvable Groups]
\label{thm:main}
For every finite family $\calF$ of finite solvable groups---of arbitrary order, Sylow structure, and Fitting height---and every constraint arity $r \ge 1$, there exists a constant $k = k(\calF, r)$, depending only on $\calF$ and $r$ and independent of the number of variables or constraints, such that cohomological $k$-consistency ($\Coh{k}$) decides every $r$-ary multi-sorted coset $\CSP$ over $\calF$ (written $\CSP(\Coset(\calF, r))$, Definition~\ref{def:coset_csp}).
\end{theorem}

The proof of Theorem~\ref{thm:main} (Sections~\ref{sec:prelims}--\ref{sec:solvable}) is self-contained and independent of the Classification of Finite Simple Groups. Together with Gkantzounis's impossibility theorem~\cite[Theorems~3.7, 3.9, and~P.3]{Gka26}, Theorem~\ref{thm:main} establishes a strict qualitative separation between cohomological $k$-consistency and non-singleton saturated affine consistency (and raw $\Z$-width) across every non-nilpotent finite solvable group; by Remark~\ref{rem:nilpotent} and~\cite[Theorem~B]{Duv26}, the same separation holds against $\Z$-affine $k$-consistency, $\mathrm{BA}^k$, $\mathrm{BLP}+\mathrm{AIP}$, and $\mathrm{CLAP}$.

\smallskip
\noindent\textbf{Further results in the expanded version~\cite{Goe26Exp}.}
In the companion expanded version~\cite{Goe26Exp}, we build on Sections~\ref{sec:prelims}--\ref{sec:solvable} together with non-solvable lifting theorems and a sharp linear-group commutator invariant (\emph{factor-commutativity}) to prove constant-width $\Coh{k}$ completeness well into the non-solvable branches of the Classification of Finite Simple Groups~\cite[Theorem~1.1]{Goe26Exp}:
\begin{itemize}[itemsep=2pt, topsep=3pt]
  \item \emph{Sporadic groups:} all $26$ sporadic simple groups and the Tits group ${}^2 F_4(2)'$ (including the Baby Monster and the Monster), their automorphism groups, universal Schur covers, and wreath products with finite solvable permutation groups~\cite[Theorems~6.2--6.3]{Goe26Exp}.
  \item \emph{Exceptional groups of Lie type:} all $10$ infinite families across every finite field $\F_q$, up to $\Aut(E_8(q))$~\cite[Theorem~7.2]{Goe26Exp}.
  \item \emph{Low-dimensional classical groups:} all six classical simple families through dimension~$16$ over every finite field, plus odd-characteristic $\Omega_{17}(q)$, all-$q$ $\mathrm{P}\Omega^-_{18}(q)$, and in characteristic~$2$ all five families through dimension~$18$ and the symplectic and orthogonal families through dimension~$24$~\cite[Theorems~8.2--8.3]{Goe26Exp}.
  \item \emph{Alternating and symmetric groups:} $A_n, S_n$ and their Schur double covers through degree~$74$~\cite[Theorem~8.4]{Goe26Exp}.
  \item \emph{Exact commutator thresholds:} the sharp boundary of factor-commutativity in every characteristic ($15 \to 16$ in odd characteristic, with a unique obstruction through dimension~$19$, and $24 \to 25$ in characteristic~$2$~\cite[Theorems~1.2 and~5.1--5.3]{Goe26Exp}).
\end{itemize}
The present focused article is self-contained and requires none of the non-solvable machinery of~\cite{Goe26Exp}.

Figure~\ref{fig:survey} (page~2) presents the Before and After landscape across both consistency hierarchies and the solvable hierarchy, and Table~\ref{tab:before_after} summarizes the prior literature against Theorem~\ref{thm:main}.

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.4cm} >{\raggedright\arraybackslash}p{5.5cm} >{\raggedright\arraybackslash}p{6.4cm}@{}}
\toprule
\textbf{Group Class} & \textbf{Best Known Before This Paper} & \textbf{Proved Here (Constant-Width $\Coh{k}$)} \\
\midrule
Finite abelian groups & Solved by $\Coh{k}$~\cite[Thm.~8]{OC22} (all ring-representable structures) & Subsumed (Theorem~\ref{thm:main}) \\
Non-abelian nilpotent groups & Solved by $\Coh{k}$~\cite[Cor.~AO.3]{Gka26} and saturated affine consistency~\cite[Thm.~3.8]{Gka26}; $\mathrm{Singleton\ BLP+AIP}$ fails on $D_4$-template~\cite{Zhu26} & Subsumed (Theorem~\ref{thm:main}); self-contained $p$-group Nullstellensatz ideal membership (Theorem~\ref{thm:nilpotent_pc}) \\
Solvable subclass $\calC$ (coprime abelian normal series: $S_3, A_4, \dots$) & Solved at $k \ge \max(3,r)$ in a November~23, 2026 GitHub draft~\cite{Duv26} (single-sorted; abelian Sylow subgroups required); saturated affine fails~\cite{Gka26} & Subsumed (Theorem~\ref{thm:main}, with constant $k(\calF,r)$; explicit $k \ge \max(3,r)$ in~\cite{Duv26}) \\
General finite solvable groups ($S_4$, non-abelian Sylows, arbitrary Fitting height) & \textbf{Open} for $\Coh{k}$~\cite{Gka26,Duv26}; saturated affine consistency fails on every non-nilpotent group~\cite{Gka26} & \textbf{All finite solvable groups solved}, arbitrary order, Sylow structure, Fitting height, and arity, CFSG-free (Theorem~\ref{thm:main}) \\
Non-solvable finite groups & Open for $\Coh{k}$~\cite{Gka26}; $\Z$-affine, $\mathrm{BA}^k$, $\mathrm{CLAP}$ fail on $S_d$ ($d \ge 18$)~\cite{LP25} & Not proved here; sporadics, exceptionals, low-dim.\ classicals, and $A_n, S_n$ ($n \le 74$) proved in expanded version~\cite{Goe26Exp} \\
\bottomrule
\end{tabular}
\caption{What was known before this paper and what is proved here, for constant-width cohomological $k$-consistency ($\Coh{k}$, with $k$ fixed for each group family and arity) on finite-group coset CSPs.}
\label{tab:before_after}
\end{table}

\subsection{Proof Overview}

The proof of Theorem~\ref{thm:main} proceeds in two modular layers, illustrated in Figure~\ref{fig:proofmap}:

\begin{enumerate}[label=\textbf{Layer~\Roman*:}, leftmargin=*, align=left]
  \item \textbf{Maltsev, Nullstellensatz, and $1$-Cocycle Foundations (Section~\ref{sec:prelims}):}
  We formulate multi-sorted coset $\CSP$s and $\Coh{k}$ concretely (Definitions~\ref{def:coset_csp}--\ref{def:cohk}). Using coordinatewise Maltsev $\Z$-convolution, we show that every $\Coh{k}$ fixpoint consists of cosets, pushes forward functorially along quotient maps, and satisfies \emph{Exact Pinning-Lifting}: whenever $\Coh{k'}$ solves a quotient class, a $\Coh{k'+m}$ fixpoint agrees identically with the projections of global quotient solutions on every $m$-tuple of variables (Theorem~\ref{thm:maltsev}). Next, we give a self-contained chief-series backward reduced row echelon form (RREF) proof of bounded-scope-width $\F_p$-Nullstellensatz ideal membership for multi-sorted $p$-group coset $\CSP$s (Theorem~\ref{thm:nilpotent_pc}), guaranteeing that every bounded-degree polynomial vanishing on all solutions of a $p$-group instance has expectation $0 \pmod p$ under every $\Z$-affine $k_{\mathrm{NS}}$-solution. Finally, we prove subdirect monolith reduction and convert any elementary abelian $p$-layer lift over a solved quotient into an exact $1$-cocycle membership criterion $\Sol(\calJ) \neq \emptyset \iff \mathbf{c}^* \in \im(\Phi)$ inside the cokernel module $\Vcok = \coker(M^{(Z)})$, together with composition-factor locality (Proposition~\ref{prop:cocycle}).

  \item \textbf{Completeness for All Finite Solvable Groups (Section~\ref{sec:solvable}):}
  Inducting strongly on $\max_{G\in\calF} |G|$ and using Proposition~\ref{prop:cocycle}(1) to eliminate non-monolithic groups, it suffices to adjoin one \emph{monolithic} solvable group $\Gamma$ (a group with a unique minimal normal subgroup $N \cong \F_p^d$) at a time, with quotient $Q = \Gamma/N$ already solved. Tagging $Z_x := N$ \emph{exclusively} on variables whose unary surviving coset surjects onto all of $Q$ reduces every other variable into a proper subgroup of smaller order.
  \begin{itemize}
    \item If $N \le Z(\Gamma)$ is \emph{central} (Section~\ref{sec:solv_central}), Philip Hall's theorem~\cite{Hal28} aligns the global quotient subgroup $\overline{H}$ coordinatewise into a Sylow $p$-part and a Hall $p'$-part (Lemma~\ref{lem:hall}); the $p'$-part acts trivially on $\Vcok$ and vanishes by powering, reducing $\mathbf{c}^* \in \im(\Phi)$ directly to Theorem~\ref{thm:nilpotent_pc} (Proposition~\ref{prop:central_solv}).
    \item If $N \not\le Z(\Gamma)$ is \emph{non-central} (Section~\ref{sec:solv_noncentral}), full-group tagging guarantees that every summand $Z_x = N$ is an irreducible $\F_p[\overline{H}]$-module, so $\Vcok$ is \emph{semisimple}. Iterated-kernel stabilization quotients out the largest cocycle-covered submodule $U^* = \Phi(K_*) \subseteq \im(\Phi)$, yielding a faithful subdirect quotient $\overline{Q}_* \hookrightarrow \prod_{j=1}^t A_j$ ($A_j \cong A := Q/C_Q(N)$) acting on $\widetilde{V} := \Vcok/U^*$ (Lemma~\ref{lem:iterated_kernel}). Because the largest normal $p$-subgroup $O_p(A)$ is trivial, the Fitting height of $\overline{Q}_*/O_{p'}(\overline{Q}_*)$ (where $O_{p'}(\overline{Q}_*)$ is the largest normal $p'$-subgroup) drops strictly below that of $A$, forcing $N_* := O_{p'}(\overline{Q}_*)$ to act nontrivially on every simple summand of $\widetilde{V}$; by coprime cohomology and inflation--restriction, the induced cocycle $\widetilde{\Phi}$ is a coboundary (Lemma~\ref{lem:fitting_coboundary}). Consequently, for every maximal submodule $W \supseteq U^*$, the stabilizer kernel of a support coordinate lands in $W$, so Dual-Socle Vanishing (Lemma~\ref{lem:dualsocle}) forces $\mathbf{c}^* \in W$. Since $\widetilde{V}$ is semisimple, its Jacobson radical is $\{0\}$, proving $\mathbf{c}^* \in U^* = \Phi(K_*) \subseteq \im(\Phi)$ and thus $\Sol(\calJ) \neq \emptyset$ (Theorem~\ref{thm:solvable}).
  \end{itemize}
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  every node/.style={execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000\centering}},
  lbox/.style={draw, rounded corners=2.5pt, align=flush center, inner sep=4.5pt, minimum height=1.18cm},
  fnd/.style={lbox, fill=accentbluefill, draw=accentblue, thick},
  red/.style={lbox, fill=accentamberfill, draw=accentamber, thick},
  c1/.style={lbox, fill=teal!12!white, draw=teal!75!black, thick},
  c2/.style={lbox, fill=accentpurplefill, draw=accentpurple, double, double distance=1.1pt, thick},
  thm/.style={lbox, fill=okgreenfill, draw=okgreen, very thick},
  arr/.style={-{Stealth[length=5.5pt]}, thick, draw=black!75}
]

\node[fnd, text width=4.95cm] (F1) at (-5.50, 0) {\textbf{Maltsev Fixpoints \&}\\\textbf{Pinning-Lifting} (Thm.~\ref{thm:maltsev})\\{\scriptsize $\calS(U)$ cosets; $\calS(U_0) = \pi_{U_0}(\Sol(\calJ))$}};
\node[fnd, text width=4.95cm] (F2) at (0, 0) {\textbf{Multi-Sorted $p$-Group}\\\textbf{Nullstellensatz} (Thm.~\ref{thm:nilpotent_pc})\\{\scriptsize Chief-series RREF; $\mathbb{E}_w[F] \equiv 0$}};
\node[fnd, text width=4.95cm] (F3) at (5.50, 0) {\textbf{Subdirect Reduction \&}\\\textbf{$1$-Cocycle} (Prop.~\ref{prop:cocycle})\\{\scriptsize $\Sol(\calJ)\neq\emptyset \iff \mathbf{c}^* \in \im(\Phi)$}};

\node[red, text width=15.95cm] (M) at (0, -2.18) {\textbf{Strong Induction on $\max_{G\in\calF} |G|$: Monolithic Reduction \& Full-Group Tagging (Section~\ref{sec:solvable})}\\[2pt]
{\scriptsize Eliminate non-monolithic order-$M$ groups (Prop.~\ref{prop:cocycle}(1)); adjoin one monolithic solvable $\Gamma$ ($N = \operatorname{Mon}(\Gamma) \cong \F_p^d$, $Q = \Gamma/N \in \calF_{i-1}$);}\\
{\scriptsize tag $Z_x := N$ exclusively on $X_{\mathrm{full}}$ ($q_x(\calS(\{x\})) = Q$), shifting every variable in $X_{\mathrm{other}}$ into a proper subgroup in $\calF_{i-1}$.}};

\node[c1, text width=6.95cm, minimum height=3.55cm] (C1) at (-4.50, -5.70) {%
\begin{minipage}[t][3.20cm][t]{\linewidth}\centering
\textbf{Case 1: Central Monolith ($N \le Z(\Gamma)$)}\\[5pt]
  {\scriptsize 1.\ \textbf{Hall Simultaneous Alignment} (Lemma~\ref{lem:hall}):\\
  $\mathbf{g}\overline{H}\mathbf{g}^{-1} = \overline{P}_p^* \cdot \overline{R}'$, with $\overline{P}_p^* = \Sol(\calJ_{Q_p})$.\\[5pt]
  2.\ \textbf{Solvable Central Lifting} (Proposition~\ref{prop:central_solv}):\\
  $\Phi(\overline{R}') = \{0\}$; $r_{\max}$-powering kills $\mathbf{z}(\tilde{\mathbf{r}})$;\\
  Thm.~\ref{thm:nilpotent_pc} on $\alpha_*(w)$ forces $\mathbf{c}^* \in \im(\Phi)$.}%
\end{minipage}};

\node[c2, text width=8.45cm, minimum height=3.55cm] (C2) at (3.75, -5.70) {%
\begin{minipage}[t][3.20cm][t]{\linewidth}\centering
\textbf{Case 2: Non-Central Monolith ($N \not\le Z(\Gamma)$)}\\[3pt]
  {\scriptsize 1.\ Full-group tagging makes $\Vcok$ \textbf{semisimple}.\\[2pt]
  2.\ \textbf{Iterated-Kernel Stabilization} (Lemma~\ref{lem:iterated_kernel}):\\
  $U^* = \Phi(K_*) \subseteq \im(\Phi)$; $\widetilde{V} = \Vcok/U^*$ faithful over $\overline{Q}_* \le \prod_j A_j$.\\[2pt]
  3.\ \textbf{Fitting-Height \& Coprime Coboundary} (Lemma~\ref{lem:fitting_coboundary}):\\
  $\pi_j(O_{p'}(\overline{Q}_*)) \neq \{1\} \implies \widetilde{\Phi}$ is a coboundary $\implies \Phi(H_1) \subseteq W$.\\[2pt]
  4.\ \textbf{Dual-Socle Vanishing} (Lemma~\ref{lem:dualsocle}):\\
  $\mathbf{c}^* \in W$ for every maximal $W \supseteq U^*$.}%
\end{minipage}};

\node[thm, text width=15.95cm] (END) at (0, -8.95) {\textbf{Theorem~\ref{thm:main} / Theorem~\ref{thm:solvable}: Completeness for All Finite Solvable Groups (CFSG-Free)}\\[2pt]
{\scriptsize In Case~2, $\mathbf{c}^* + U^* \in \Rad_{\overline{H}}(\widetilde{V}) = \{0\} \implies \mathbf{c}^* \in U^* = \Phi(K_*) \subseteq \im(\Phi) \implies \Sol(\calJ) \neq \emptyset$.}};

\draw[arr] (F1.south) -- (M.north -| F1.south);
\draw[arr] (F2.south) -- (M.north -| F2.south);
\draw[arr] (F3.south) -- (M.north -| F3.south);
\draw[arr] (M.south -| C1.north) -- (C1.north);
\draw[arr] (M.south -| C2.north) -- (C2.north);
\draw[arr] (C1.south) -- (END.north -| C1.south);
\draw[arr] (C2.south) -- (END.north -| C2.south);

\end{tikzpicture}
\caption{\textbf{Proof architecture for Theorem~\ref{thm:main} (CFSG-free).} The three foundational tools of Section~\ref{sec:prelims} (blue) feed a single strong induction on group order (amber) that splits each monolithic solvable extension $1 \to N \to \Gamma \to Q \to 1$ into a central case (teal, single border, Section~\ref{sec:solv_central}) and a non-central case (purple, double border, Section~\ref{sec:solv_noncentral}), closing every finite solvable family in Theorem~\ref{thm:solvable} (green).}
\label{fig:proofmap}
\end{figure}

\section{Preliminaries}
\label{sec:prelims}

\subsection{Multi-Sorted Coset CSPs and Cohomological \texorpdfstring{$k$}{k}-Consistency}

Throughout this paper, every group is finite unless explicitly stated otherwise. We fix two elementary conventions:
\begin{itemize}
  \item \textbf{Left conjugation action and left-kernel normal form:} For an extension $1 \to Z \to K \xrightarrow{\pi} Q \to 1$ with $Z$ abelian (written additively) and a fixed section $\sigma : Q \to K$ satisfying $\sigma(1) = 1$, every element $y \in K$ writes uniquely as $y = z\,\sigma(q)$ with $z \in Z$ and $q = \pi(y)$, and $K$ acts on $Z$ on the left by $a \cdot z := aza^{-1}$ (inducing the left action $q \cdot z := \sigma(q) z \sigma(q)^{-1}$ of $Q$ on $Z$).
  \item \textbf{Projections and quotients:} On a direct product $\prod_{x\in X} K_x$, $\pi_U$ and $\pi_x$ denote the coordinate projections onto a subset $U \subseteq X$ or a single coordinate $x \in X$; when quotienting each $K_x$ by a normal subgroup $Z_x$, we write $q_x : K_x \twoheadrightarrow K_x/Z_x$ for the single-group quotient map and $\pi_U : \prod_{x\in U} K_x \twoheadrightarrow \prod_{x\in U} (K_x/Z_x)$ for the induced product map. In Section~\ref{sec:intro}, $D_4$ denotes the dihedral group of order~$8$, matching~\cite{Zhu26}.
\end{itemize}

\needspace{6\baselineskip}
\begin{definition}[Multi-sorted coset CSP]
\label{def:coset_csp}
Let $\calF$ be a finite family of finite groups and $r \ge 1$ an integer. An instance $\calJ = (X, \{K_x\}_{x\in X}, \calC)$ of $\CSP(\Coset(\calF, r))$ consists of a finite variable set $X$, a domain group $K_x \in \calF$ for each $x \in X$, and a finite set $\calC$ of constraints, where each constraint $C \in \calC$ has scope $S_C \subseteq X$ of arity $|S_C| \le r$ and specifies a coset $g_C H_C \subseteq \prod_{x\in S_C} K_x$ (with $H_C \le \prod_{x\in S_C} K_x$ a subgroup and $g_C \in \prod_{x\in S_C} K_x$). The solution set is
\[
  \Sol(\calJ) := \Bigl\{\mathbf{x} \in \prod_{x\in X} K_x : \mathbf{x}|_{S_C} \in g_C H_C \text{ for all } C \in \calC\Bigr\}.
\]
Every domain group $K_x$ carries the canonical Maltsev operation $m_x(a,b,c) := ab^{-1}c$, which preserves every coset $g_C H_C$ coordinatewise.
\end{definition}

Following \'O~Conghaile~\cite{OC22} and Lichter--Pago~\cite[Section~5.4]{LP25}, we define cohomological $k$-consistency concretely via iterative $k$-consistency and pinned integer-affine relaxations (Figure~\ref{fig:pinning}). Intuitively, ordinary unpinned $\Z$-affine $k$-consistency asks only for a single global integer-weighted combination of surviving local tuples, which can average out mutually incompatible local branches across distinct primes~\cite{LP25,Gka26}. Requiring a separate $\Z$-affine solution \emph{pinned} at each surviving local tuple $s_0 \in \calS(U_0)$ ($w_{U_0} = \mathbf{e}_{s_0}$) and iterating this pruning with $k$-consistency forces every surviving local tuple to carry its own $\Z$-affine solution of the entire instance, enabling exact quotient lifting (Theorem~\ref{thm:maltsev}(3)).

\needspace{6\baselineskip}
\begin{definition}[Cohomological $k$-consistency $\Coh{k}$]
\label{def:cohk}
Let $\calJ = (X, \{K_x\}_{x\in X}, \calC)$ be an $r$-ary coset $\CSP$ and let $k \ge r$. Write $\binom{X}{\le k} := \{U \subseteq X : |U| \le k\}$. The algorithm $\Coh{k}$ maintains a family of surviving local partial assignments $\calS = \{\calS(U) \subseteq \prod_{x\in U} K_x\}_{U \in \binom{X}{\le k}}$, initialized by setting $\calS(U)$ to the set of tuples on $U$ compatible with all constraints $C$ whose scope satisfies $S_C \subseteq U$, and iterates the following two pruning rules to a fixpoint:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{$k$-consistency:} For all $W \subseteq U \in \binom{X}{\le k}$, replace $\calS(W)$ by $\calS(W) \cap \pi_W(\calS(U))$ and remove from $\calS(U)$ all $t$ with $\pi_W(t) \notin \calS(W)$.
  \item \textbf{Pinned $\Z$-affine pruning (pinning a single local tuple $s_0 \in \calS(U_0)$):} Applied to a $k$-consistent family $\calS$ simultaneously across all surviving tuples at once: keep a tuple $s_0 \in \calS(U_0)$ ($U_0 \in \binom{X}{\le k}$) only if there exists a \emph{$\Z$-affine $k$-solution pinned at $(U_0, s_0)$}, meaning integer vectors $w = \{w_U \in \Z^{\calS(U)}\}_{U \in \binom{X}{\le k}}$ satisfying
  \[
    \sum_{t \in \calS(U)} w_U(t) = 1, \qquad
    \sum_{\substack{t \in \calS(U) \\ t|_W = s}} w_U(t) = w_W(s) \quad (\forall W \subseteq U,\, s \in \calS(W)), \qquad
    w_{U_0} = \mathbf{e}_{s_0},
  \]
  where $\mathbf{e}_{s_0}(t) = \mathbf{1}_{t = s_0}$.
\end{enumerate}
The algorithm \emph{accepts} if the resulting fixpoint $\calS$ is non-empty (equivalently $\calS(\emptyset) \neq \emptyset$) and \emph{rejects} otherwise. More generally, a family $\calS$ contained in the initial sets is \emph{$\Coh{k}$-stable} if neither rule~(1) nor rule~(2) removes any tuple from it. Because $\Coh{k}$-stable families are closed under coordinatewise union, every instance admits a unique greatest $\Coh{k}$-stable family---the \emph{fixpoint} computed by $\Coh{k}$ (so the order of rules~(1) and~(2) does not affect the output)---and $\Coh{k}$ accepts iff a non-empty $\Coh{k}$-stable family exists. Running rule~(1) alone yields the greatest $k$-consistent family $\calS_0$; an (unpinned) \emph{$\Z$-affine $k$-solution} of $\calJ$ is a family $w$ satisfying the sum-$1$ and marginalization equations of rule~(2) on $\calS_0$ without the pinning condition, and \emph{$\Z$-affine $k$-consistency} accepts iff $\calS_0$ is non-empty and admits such a $w$~\cite{DO24,LP25}. We say $\Coh{k}$ \emph{decides} (or \emph{solves}) $\CSP(\Coset(\calF, r))$ if every instance accepted by $\Coh{k}$ has $\Sol(\calJ) \neq \emptyset$. (Soundness is immediate: any global solution $\mathbf{x} \in \Sol(\calJ)$ yields pinned indicators $w_U = \mathbf{e}_{\mathbf{x}|_U}$ and survives all rounds, so whenever $\Coh{k}$ decides the class, it accepts exactly the satisfiable instances.)
\end{definition}

For fixed $k$, each pruning step solves polynomially many linear systems over $\Z$ (via Hermite normal form), so $\Coh{k}$ runs in deterministic polynomial time in the input size~\cite{OC22,LP25}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  every node/.style={execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000\centering}},
  panel/.style={draw, rounded corners=3pt, thick},
  box/.style={draw, rounded corners=2pt, align=flush center, inner sep=4.5pt},
  failbox/.style={box, preaction={fill=failredfill}, pattern=north east lines, pattern color=failred!45!white, draw=failred, thick},
  okbox/.style={box, fill=okgreenfill, draw=okgreen, thick},
  arr/.style={-{Stealth[length=5.5pt]}, thick, draw=black!75}
]

\draw[panel, draw=failred, fill=failredfill!22!white] (-8.10, 4.75) rectangle (8.10, 0.25);
\node[font=\footnotesize\bfseries, text=failred!85!black] at (0, 4.38) {(A) Unpinned $\Z$-Affine Relaxations: One Global Combination (Fails on Non-Nilpotent Groups)};

\node[box, fill=white, draw=failred!75!black, text width=5.6cm] (B1) at (-4.15, 3.55) {\textbf{Local branch $1$} ($p$-prime weight $u p^a$)};
\node[box, fill=white, draw=failred!75!black, text width=5.6cm] (B2) at (4.15, 3.55) {\textbf{Local branch $2$} ($q$-prime weight $v q^b$)};
\node[failbox, text width=14.0cm] (AVG) at (0, 2.25) {\textbf{Single global $\Z$-linear combination:} $w = u p^a \nu^{(p)} + v q^b \nu^{(q)}$\\{\scriptsize B\'ezout sum $u p^a + v q^b = 1$ averages incompatible local branches globally}};
\node[box, fill=white, draw=failred!70!black, dashed, thick, text width=14.0cm] (NO) at (0, 0.85) {\scriptsize No individual tuple $s_0 \in \calS(U_0)$ must carry its own $\Z$-affine solution $\implies$ \textbf{quotient pinning fails}.};

\draw[arr] (B1.south) -- (AVG.north -| B1.south);
\draw[arr] (B2.south) -- (AVG.north -| B2.south);
\draw[arr] (AVG.south) -- (NO.north);

\draw[-{Stealth[length=6.5pt]}, very thick, draw=okgreen!85!black] (0, 0.22) -- (0, -0.56);
\node[fill=white, inner sep=2pt, font=\scriptsize\bfseries, text=okgreen!85!black, anchor=west] at (0.22, -0.17) {Add per-tuple pinning ($w_{U_0} = \mathbf{e}_{s_0}$)};

\draw[panel, draw=okgreen, fill=okgreenfill!25!white] (-8.10, -0.60) rectangle (8.10, -5.55);
\node[font=\footnotesize\bfseries, text=okgreen!85!black] at (0, -0.98) {(B) Pinned Cohomological $k$-Consistency ($\Coh{k}$, Definition~\ref{def:cohk})};

\node[box, fill=white, draw=okgreen!75!black, text width=14.6cm] (PIN) at (0, -1.78) {\textbf{Every surviving tuple} $s_0 \in \calS(U_0)$ ($|U_0| \le k$) admits a pinned $\Z$-affine solution ($w_{U_0} = \mathbf{e}_{s_0}$)};
\node[okbox, text width=6.5cm, minimum height=1.30cm] (MC) at (-3.75, -3.26) {\textbf{Maltsev $\Z$-convolution:}\\$w^{(1)} \star_m w^{(2)} \star_m w^{(3)}$\\{\scriptsize keeps every surviving set $\calS(U)$ a coset}};
\node[okbox, text width=6.5cm, minimum height=1.30cm] (SL) at (3.75, -3.26) {\textbf{Slice on $\calJ|_{U_0 = s_0}$:}\\$w'_W(t) := w_{W\cup U_0}(t, s_0)$\\{\scriptsize yields a $\Coh{k'}$-stable slice}};
\node[box, fill=white, draw=okgreen!80!black, very thick, text width=14.6cm] (EPL) at (0, -4.84) {\textbf{Exact Pinning-Lifting (Thm.~\ref{thm:maltsev}(3)):} $\calS(U_0) = \pi_{U_0}(\Sol(\calJ))$ on $|U_0| \le m \implies$ exact quotient~$\overline{H}$.};

\draw[arr] (PIN.south -| MC.north) -- (MC.north);
\draw[arr] (PIN.south -| SL.north) -- (SL.north);
\draw[arr] (MC.south) -- (EPL.north -| MC.south);
\draw[arr] (SL.south) -- (EPL.north -| SL.south);

\end{tikzpicture}
\caption{\textbf{Why pinning breaks the affine barrier.} (A)~Schematic (diagonally hatched red): an unpinned affine relaxation requires only a single global integer combination, which can average mutually incompatible local branches; non-singleton saturated affine consistency and raw $\Z$-width fail on every non-nilpotent finite group~\cite[Theorems~3.9 and~P.3]{Gka26}, and unpinned $\Z$-affine $k$-consistency does as well~\cite[Theorem~B]{Duv26} (and Remark~\ref{rem:nilpotent}; cf.~\cite{LP25}). (B)~Cohomological $k$-consistency ($\Coh{k}$, Definition~\ref{def:cohk}, solid green) tests every surviving local tuple $s_0 \in \calS(U_0)$ individually with a pinned $\Z$-affine solution ($w_{U_0} = \mathbf{e}_{s_0}$). Maltsev $\Z$-convolution preserves coset structure, and slicing yields Exact Pinning-Lifting (Theorem~\ref{thm:maltsev}), turning every layer lift into an exact $1$-cocycle membership problem (Proposition~\ref{prop:cocycle}).}
\label{fig:pinning}
\end{figure}

\subsection{Maltsev Fixpoints, Functorial Quotients, and Exact Pinning-Lifting}

\begin{theorem}[Maltsev Fixpoint Structure and Exact Pinning-Lifting]
\label{thm:maltsev}
Let $\calJ = (X, \{K_x\}_{x\in X}, \calC)$ be an $r$-ary coset $\CSP$ and let $k \ge r$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Coset preservation via Maltsev $\Z$-convolution:} If $\calS$ is the fixpoint of $\Coh{k}$, assumed non-empty, then for every $U \in \binom{X}{\le k}$, the surviving set $\calS(U)$ is a coset of a subgroup of $\prod_{x\in U} K_x$.
  \item \textbf{Functorial quotient pushforward:} Let $\calS$ be any non-empty $\Coh{k}$-stable family on $\calJ$, and let $q_x : K_x \twoheadrightarrow \overline{K}_x$ ($x \in X$) be group surjections with induced product maps $\pi_U$. Define the refined quotient instance $\overline{\calJ}_{\calS}$ on domains $\{\overline{K}_x\}$ with constraints $\pi_{S_C}(\calS(S_C))$ ($C \in \calC$) and $\pi_U(\calS(U))$ ($|U| \le r$)---a coset $\CSP$ whenever $\calS$ is Maltsev-closed, in particular when $\calS$ is the fixpoint by part~(1)---or any coarser quotient instance satisfied by $\pi(\calS)$. Then $\overline{\calS}(U) := \pi_U(\calS(U))$ is a non-empty $\Coh{k}$-stable family on that quotient instance; on $\overline{\calJ}_{\calS}$, for every $U \in \binom{X}{\le r}$, $\overline{\calS}(U)$ equals the $U$-component of the fixpoint of $\Coh{k}$ on $\overline{\calJ}_{\calS}$.
  \item \textbf{Exact Pinning-Lifting:} Suppose $\Coh{k'}$ decides a pinning-closed class $\calC_{\mathrm{dom}}$ of coset $\CSP$s (meaning fixing any variable $x=a$ stays in $\calC_{\mathrm{dom}}$), and $\calJ \in \calC_{\mathrm{dom}}$. If $\calS$ is any non-empty $\Coh{k'+m}$-stable family ($m \ge 1$), then for every $U_0 \subseteq X$ with $|U_0| \le m$,
  \[
    \calS(U_0) \subseteq \pi_{U_0}(\Sol(\calJ)),
  \]
  with equality $\calS(U_0) = \pi_{U_0}(\Sol(\calJ))$ whenever $\calS$ is the fixpoint of $\Coh{k'+m}$ or whenever $\calS(U_0)$ is imposed as a constraint of $\calJ$ (as holds on every scope $S_C$ and every $|U_0| \le r$ of $\overline{\calJ}_{\calS}$ in part~(2)).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since the order of rules~(1) and~(2) does not change the greatest $\Coh{k}$-stable family, we compute $\calS$ by alternating full $k$-consistency (rule~(1) to fixpoint) with simultaneous rounds of rule~(2) applied to all surviving tuples at once. We show by induction on rounds that every $\calS^{(t)}(U)$ is closed under the coordinatewise Maltsev operation $m_U(a,b,c) = ab^{-1}c$. This holds initially because constraints are cosets, and $k$-consistency clearly preserves Maltsev closure (intersections, projections, and preimages of cosets remain cosets). For a pinned $\Z$-affine pruning step applied to a $k$-consistent Maltsev-closed family $\calS^{(t)}$, suppose $s_1, s_2, s_3 \in \calS^{(t)}(U_0)$ survive with pinned $\Z$-affine $k$-solutions $w^{(1)}, w^{(2)}, w^{(3)}$ supported on $\calS^{(t)}$. Define the coordinatewise Maltsev $\Z$-convolution
\[
  (w^{(1)} \star_m w^{(2)} \star_m w^{(3)})_U(s) := \sum_{\substack{t_1, t_2, t_3 \in \calS^{(t)}(U) \\ m_U(t_1,t_2,t_3) = s}} w^{(1)}_U(t_1)\, w^{(2)}_U(t_2)\, w^{(3)}_U(t_3).
\]
By induction hypothesis, $m_U(t_1,t_2,t_3) \in \calS^{(t)}(U)$, keeping the support inside $\calS^{(t)}(U)$. Summing over $s \in \calS^{(t)}(U)$ gives the product $\prod_{j=1}^3 \sum_{t_j} w^{(j)}_U(t_j) = 1$; marginalizing to $W \subseteq U$ commutes with $m_U$ because $m_U$ acts coordinatewise; and on $U_0$, the convolution equals $\mathbf{e}_{s_1} \star_m \mathbf{e}_{s_2} \star_m \mathbf{e}_{s_3} = \mathbf{e}_{m_{U_0}(s_1,s_2,s_3)}$. Thus $m_{U_0}(s_1,s_2,s_3)$ also survives, so $\calS^{(t+1)}(U_0)$ is a coset.

(2) Clearly $\overline{\calS}$ satisfies $k$-consistency. For any $\bar{s}_0 \in \overline{\calS}(U_0)$, pick $s_0 \in \calS(U_0)$ with $\pi_{U_0}(s_0) = \bar{s}_0$ and a $\Z$-affine $k$-solution $w$ pinned at $(U_0, s_0)$. Pushing forward via $\overline{w}_U(\bar{t}) := \sum_{t \in \calS(U),\, \pi_U(t)=\bar{t}} w_U(t)$ preserves sum~$1$, marginalization, and pinning $\overline{w}_{U_0} = \mathbf{e}_{\bar{s}_0}$, so $\overline{\calS}$ is $\Coh{k}$-stable. On any $U \in \binom{X}{\le r}$, $\overline{\calS}(U)$ is imposed as a constraint of $\overline{\calJ}_{\calS}$, so the greatest stable family (fixpoint) on $\overline{\calJ}_{\calS}$ both contains $\overline{\calS}(U)$ and is contained in $\overline{\calS}(U)$, forcing equality on $U$.

(3) Fix $s_0 \in \calS(U_0)$ with $|U_0| \le m$, and consider the pinned instance $\calJ|_{U_0 = s_0}$. For every $W \subseteq X$ with $|W| \le k'$, define the slice
\[
  \calS_{s_0}(W) := \bigl\{t \in \calS(W) : t|_{W \cap U_0} = s_0|_{W \cap U_0} \text{ and } (t, s_0) \in \calS(W \cup U_0)\bigr\},
\]
where $(t, s_0)$ denotes the unique tuple on $W \cup U_0$ agreeing with $t$ on $W$ and $s_0$ on $U_0$. Since $|W \cup U_0| \le k'+m$, $\calS_{s_0}$ is non-empty and $k'$-consistent. Given any $t_0 \in \calS_{s_0}(W_0)$ ($|W_0| \le k'$), take a $\Z$-affine $(k'+m)$-solution $w$ of $\calS$ pinned at $(W_0 \cup U_0, (t_0, s_0))$, and set $w'_W(t) := w_{W \cup U_0}(t, s_0)$. By marginalizing $w$ from $W \cup U_0$ to $U_0$ at $s_0$ and from $W \cup U_0$ to $W' \cup U_0$ at $(t', s_0)$, the family $w'$ has sum $w_{U_0}(s_0) = 1$, marginalizes correctly on all $W' \subseteq W$ of size $\le k'$, and satisfies $w'_{W_0} = \mathbf{e}_{t_0}$ (since $w_{W_0 \cup U_0} = \mathbf{e}_{(t_0, s_0)}$). Thus $\calS_{s_0}$ is a non-empty $\Coh{k'}$-stable family on $\calJ|_{U_0 = s_0} \in \calC_{\mathrm{dom}}$, so $\Coh{k'}$ accepts $\calJ|_{U_0 = s_0}$ and $\Sol(\calJ|_{U_0 = s_0}) \neq \emptyset$, i.e., $s_0 \in \pi_{U_0}(\Sol(\calJ))$, proving $\calS(U_0) \subseteq \pi_{U_0}(\Sol(\calJ))$. The reverse inclusion $\pi_{U_0}(\Sol(\calJ)) \subseteq \calS(U_0)$ holds by soundness when $\calS$ is the fixpoint of $\Coh{k'+m}$, and holds tautologically whenever $\calS(U_0)$ is imposed as a constraint of $\calJ$.
\end{proof}

\subsection{Multi-Sorted \texorpdfstring{$p$}{p}-Group Nullstellensatz Ideal Membership}

The algebraic engine feeding every prime-power step in Section~\ref{sec:solvable} is a bounded-scope-width $\F_p$-Nullstellensatz ideal membership theorem for multi-sorted finite $p$-groups: any low-degree polynomial vanishing on all global solutions of a $p$-group coset $\CSP$ can be proved zero from the constraint equations using only constant variable scope, forcing its $\F_p$-expectation under every $\Z$-affine $k_{\mathrm{NS}}$-solution to vanish. (Bounded-width ideal membership for many-sorted nilpotent Maltsev algebras was also studied in~\cite[Lemma~E.2 and Theorem~I.3]{Gka26}; we give a self-contained group-specialized chief-series RREF proof here to supply the exact scope-width form invoked in Section~\ref{sec:solvable}.)

\smallskip
\noindent\textbf{Chief-series polynomial setup.}
Let $p$ be a prime and $\calF_p$ a finite family of finite $p$-groups. Fix for each $G \in \calF_p$ of order $p^{L_G}$ a descending central chief series $G = G_0 \trianglerighteq G_1 \trianglerighteq \dots \trianglerighteq G_{L_G} = \{1\}$ ($[G, G_{j-1}] \le G_j$, $|G_{j-1}/G_j| = p$), identifying $G$ bijectively with $\F_p^{L_G}$ via coordinates $(x^{(1)}, \dots, x^{(L_G)})$ ($x^{(j)}$ parametrizing $G_{j-1}/G_j$) so that
\[
  (x \cdot y)^{(j)} = x^{(j)} + y^{(j)} + \omega_{G,j}(x^{(<j)}; y^{(<j)})
\]
for an $\F_p$-polynomial $\omega_{G,j}$ depending only on layers $< j$. For any monomial $m$ in $\{x_v^{(j)}\}$, let $\supp_\Gamma(m) \subseteq X$ be the set of $\CSP$ variables appearing in $m$, and define the \emph{group-variable degree} $\deg_\Gamma(P) := \max_m |\supp_\Gamma(m)|$. For a polynomial $P = \sum_m c_m m$ with $\deg_\Gamma(P) \le k$ and any $\Z$-affine $k$-solution $w$ of an instance $\calJ_p$ on its greatest $k$-consistent family $\calS$, define the $\F_p$-expectation
\[
  \mathbb{E}_w[P] := \sum_m c_m \sum_{\mathbf{t} \in \calS(\supp_\Gamma(m))} w_{\supp_\Gamma(m)}(\mathbf{t})\, m(\mathbf{t}) \pmod p.
\]
Let $I(\calJ_p)$ be the ideal generated by the coset-defining polynomials of $\calJ_p$ (any family of $\F_p$-polynomials on each scope $S_C$ whose common zeros in $\prod_{x\in S_C}\F_p^{L_{K_x}}$ are $g_C H_C$, such as $e_C^{(j)}$ below; changing generating sets on $S_C$ stays within scope-width $r$) and the field axioms $(x_v^{(j)})^p - x_v^{(j)}$. A \emph{Nullstellensatz representation} $F = \sum_i Q_i A_i$ ($A_i$ generators of $I(\calJ_p)$) has \emph{scope-width} at most $k$ if $|\supp_\Gamma(m) \cup \supp_\Gamma(A_i)| \le k$ for every $A_i$ and every monomial $m$ of $Q_i$. Notice that taking $\F_p$-linear combinations of Nullstellensatz representations never increases scope-width, while multiplying a representation of scope-width $\le \kappa$ by a polynomial of $\deg_\Gamma \le d$ increases scope-width by at most $d$.

\begin{theorem}[Multi-Sorted $p$-Group Nullstellensatz Ideal Membership]
\label{thm:nilpotent_pc}
Let $p$ be a prime, let $\calF_p$ be a finite family of finite $p$-groups, and let $r, M_0 \ge 1$. There exists a constant $k_{\mathrm{NS}} = k_{\mathrm{NS}}(\calF_p, r, M_0)$ such that for every satisfiable $r$-ary coset $\CSP$ instance $\calJ_p$ over $\calF_p$ with $W := \Sol(\calJ_p)$ and every polynomial $F \in \F_p[\{x_v^{(j)}\}]$ with $\deg_\Gamma(F) \le r$ and total degree $\le M_0$ vanishing identically on $W$, $F$ admits a Nullstellensatz representation in $I(\calJ_p)$ of scope-width at most $k_{\mathrm{NS}}$. In particular, for every $\Z$-affine $k_{\mathrm{NS}}$-solution $w$ of $\calJ_p$, $\mathbb{E}_w[F] \equiv 0 \pmod p$. Moreover, if $\calJ_p$ is unsatisfiable, then $1$ admits a Nullstellensatz representation in $I(\calJ_p)$ of scope-width at most $k_{\mathrm{NS}}(\calF_p, r, 1)$.
\end{theorem}

To keep the proof transparent, we isolate its two structural ingredients before assembling the theorem. Put $L := \max_{G \in \calF_p} L_G$; if $L = 0$, every domain is trivial and Theorem~\ref{thm:nilpotent_pc} holds immediately with $k_{\mathrm{NS}} = r$. Otherwise $L \ge 1$, and padding shorter groups with trivial top coordinates $x_v^{(j)} = 0$ (enforced by unary constraints $x_v^{(j)} = 0$ in $I(\calJ_p)$) lets us assume every domain has $L$ central layers. Write $X = \{1,\dots,n\}$ and $\mathbf{x}^{(j)} = (x_1^{(j)}, \dots, x_n^{(j)}) \in \F_p^n$. For each constraint $C$ ($g_C H_C$ on scope $S_C$, $|S_C| \le r$) and each layer $j \in \{1,\dots,L\}$, the layer-$j$ fiber of $H_C$ over its projection to layers $< j$ is an $\F_p$-subspace $K_{C,j} \le \F_p^{S_C}$ defined by a parity-check matrix $M_{K_{C,j}}$, giving the layer-$j$ polynomial equations
\begin{equation}
\label{eq:layer_j}
  e_C^{(j)}(\mathbf{x}) := M_{K_{C,j}} \mathbf{x}^{(j)}|_{S_C} - \mathbf{q}_C^{(j)}(\mathbf{x}^{(<j)}|_{S_C}) = \mathbf{0},
\end{equation}
where $\deg_\Gamma(\mathbf{q}_C^{(j)}) \le r$ and total degree $\deg(\mathbf{q}_C^{(j)}) \le M_{\mathrm{con}}(\calF_p, r)$. Let $M^{(j)}$ be the global stacked matrix of all $M_{K_{C,j}}$, and let $W_j$ denote the set of global assignments to layers $1,\dots,j$ compatible with the layer-$(\le j)$ projection of every constraint $C$. Whenever $W_{j-1} \neq \emptyset$, fix $\mathbf{g}_{j-1} \in W_{j-1}$, so $W_{j-1} = \mathbf{g}_{j-1} H_{j-1}$ where $H_{j-1}$ is the solution subgroup of the homogenized layer-$(\le j-1)$ system.

\begin{claim}[Group-Homomorphism Property of Layer-$j$ Compatibility Polynomials]
\label{clm:hom}
Assume $W_{j-1} \neq \emptyset$. For any linear dependence $\boldsymbol{\lambda} \in \ker((M^{(j)})^T)$, define the compatibility polynomial
\[
  F_{\boldsymbol{\lambda}}(\mathbf{x}^{(<j)}) := \sum_C \boldsymbol{\lambda}_C^T e_C^{(j)}(\mathbf{x}) = -\sum_C \boldsymbol{\lambda}_C^T \mathbf{q}_C^{(j)}(\mathbf{x}^{(<j)}|_{S_C}),
\]
which already has a Nullstellensatz representation in $I(\calJ_p)$ of scope-width at most $r$. Then the shifted map $F_{\boldsymbol{\lambda},0}(\mathbf{h}) := F_{\boldsymbol{\lambda}}(\mathbf{g}_{j-1}\mathbf{h}) - F_{\boldsymbol{\lambda}}(\mathbf{g}_{j-1})$ is a group homomorphism $H_{j-1} \to (\F_p, +)$.
\end{claim}

\begin{proof}
For any $\mathbf{h}, \mathbf{h}' \in H_{j-1}$ and each constraint $C$, because $\mathbf{g}_{j-1}, \mathbf{g}_{j-1}\mathbf{h}, \mathbf{g}_{j-1}\mathbf{h}' \in W_{j-1}$, we can lift $\mathbf{g}_{j-1}|_{S_C}$ \emph{locally} to $\tilde{\mathbf{g}}_C \in g_C H_C$ and $\mathbf{h}|_{S_C}, \mathbf{h}'|_{S_C}$ locally to $\tilde{\mathbf{h}}_C, \tilde{\mathbf{h}}'_C \in H_C$. By the coordinatewise $2$-cocycle law for layer~$j$, the alternating sum
\[
  (\tilde{\mathbf{g}}_C \tilde{\mathbf{h}}_C \tilde{\mathbf{h}}'_C)^{(j)} - (\tilde{\mathbf{g}}_C \tilde{\mathbf{h}}_C)^{(j)} - (\tilde{\mathbf{g}}_C \tilde{\mathbf{h}}'_C)^{(j)} + \tilde{\mathbf{g}}_C^{(j)} = \mathbf{u}|_{S_C}
\]
depends only on the \emph{global} vector $\mathbf{u} := \boldsymbol{\Omega}_j(\mathbf{g}_{j-1}\mathbf{h}; \mathbf{h}') - \boldsymbol{\Omega}_j(\mathbf{g}_{j-1}; \mathbf{h}') \in \F_p^X$ (where $\boldsymbol{\Omega}_j$ collects the coordinatewise cocycles $\omega_{K_v, j}$). Multiplying on the left by $M_{K_{C,j}}$ on each scope $S_C$ yields
\[
  \mathbf{q}_C^{(j)}(\mathbf{g}_{j-1}\mathbf{h}\mathbf{h}') - \mathbf{q}_C^{(j)}(\mathbf{g}_{j-1}\mathbf{h}) - \mathbf{q}_C^{(j)}(\mathbf{g}_{j-1}\mathbf{h}') + \mathbf{q}_C^{(j)}(\mathbf{g}_{j-1}) = M_{K_{C,j}}\mathbf{u}|_{S_C}.
\]
Weighting by $\boldsymbol{\lambda}_C^T$ and summing over $C$ annihilates the right-hand side identically because $(\boldsymbol{\lambda}^T M^{(j)})\mathbf{u} = 0$, proving $F_{\boldsymbol{\lambda},0}(\mathbf{h}\mathbf{h}') = F_{\boldsymbol{\lambda},0}(\mathbf{h}) + F_{\boldsymbol{\lambda},0}(\mathbf{h}')$.
\end{proof}

\begin{lemma}[Backward Simultaneous RREF Parameterization]
\label{lem:backward_rref}
For each $j \in \{1,\dots,L\}$, there exist constants $d_j, D_j, \kappa_j$ depending only on $(\calF_p, r)$ such that either:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $W_j = \emptyset$ and $1 \in I(\calJ_p)$ has a Nullstellensatz representation of scope-width at most $\kappa_j$; or
  \item $W_j \neq \emptyset$ and $W_j$ admits a bijection $\Psi_j : \F_p^{m_j} \xrightarrow{\sim} W_j$ expressing every coordinate $x_i^{(a)}$ ($a \le j$) as an $\F_p$-polynomial in free single-variable parameters $t_\alpha^{(b)} = x_{i_\alpha}^{(b)}$ ($b \le a$), affine-linear with constant coefficients in $\{t_\alpha^{(a)}\}$ plus a polynomial in strictly lower-layer parameters $\{t_\alpha^{(b)} : b < a\}$, with $\deg_\Gamma(\Psi_{j,i,a}) \le d_j$ and total degree $\le D_j$, such that every defining relation $x_i^{(a)} - \Psi_{j,i,a}(\mathbf{t})$ admits a Nullstellensatz representation in $I(\calJ_p)$ of scope-width at most $\kappa_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
We induct on $j = 1, \dots, L$. \emph{Base case ($j = 1$).} Equation~\eqref{eq:layer_j} gives the pure $\F_p$-linear system $M^{(1)} \mathbf{x}^{(1)} = \mathbf{q}^{(1)}$ (where $\mathbf{q}^{(1)}$ stacks the constant vectors $\mathbf{q}_C^{(1)}$): if inconsistent, Gaussian elimination yields a linear combination of rows of $e_C^{(1)}$ equal to $1$ at scope-width $\le r$; if consistent, reduced row echelon form (RREF) expresses every pivot coordinate linearly in the free variables ($\deg_\Gamma = 1$) via $\F_p$-linear combinations of $e_C^{(1)}$ (scope-width $\le r$).

\emph{Inductive step ($j-1 \to j$).} Assume $W_{j-1} \neq \emptyset$ with parameterization $\Psi_{j-1}$. For each $\boldsymbol{\lambda} \in \ker((M^{(j)})^T)$, substitute $\Psi_{j-1}$ into every monomial of $F_{\boldsymbol{\lambda}}(\mathbf{x}^{(<j)})$ by factor-by-factor telescoping ($\prod_{\ell=1}^t u_\ell - \prod_{\ell=1}^t v_\ell = \sum_{s=1}^t u_1\cdots u_{s-1}(u_s - v_s)v_{s+1}\cdots v_t$, replacing one coordinate $x_i^{(a)}$ at a time in each monomial of degree at most $M_{\mathrm{con}}$ by $\Psi_{j-1,i,a}(\mathbf{t})$) and reduce each exponent modulo the field axioms $t_\alpha^p - t_\alpha$. Since each factor $u_s - v_s$ has scope-width at most $\kappa_{j-1}$ and the remaining at most $M_{\mathrm{con}} - 1$ factors each have $\deg_\Gamma \le \max(1, d_{j-1})$, neither operation exceeds scope-width $\kappa_{j-1} + M_{\mathrm{con}} \max(1, d_{j-1})$ (independent of $n$), and this yields the unique reduced polynomial $\widetilde{F}_{\boldsymbol{\lambda}}(\mathbf{t})$ of degree $\le p-1$ in each parameter.

\emph{Backward simultaneous RREF ($a = j-1, j-2, \dots, 1$).} At stage $a$, consider the \emph{residual} compatibility equations $\widetilde{F}_{\boldsymbol{\lambda}'}(\mathbf{t})$ obtained after simultaneous RREF at layers $j-1, \dots, a+1$ has cancelled all layer-$(>a)$ free parameters from them purely by $\F_p$-linear row combinations (so $\boldsymbol{\lambda}' \in \ker((M^{(j)})^T)$ remains a valid row dependence). Because each such residual equation has zero dependence on all layer-$(>a)$ free parameters, its shifted homomorphism $F_{\boldsymbol{\lambda}',0}$ (Claim~\ref{clm:hom}) vanishes identically on the kernel $N_a := H_{j-1} \cap \ker(\pi_{\le a})$ (the subgroup with trivial coordinates on layers $\le a$) and therefore descends to a homomorphism on $H_a := H_{j-1}/N_a \hookrightarrow \prod_{v\in X}(K_v / G_{v,a})$, where layer~$a$ is \emph{central}. Shifting any surviving layer-$a$ free parameter $t_\alpha^{(a)} \mapsto t_\alpha^{(a)} + \delta$ while keeping all other layers $\le a$ fixed multiplies $\pi_{\le a}(\Psi_{j-1}(\mathbf{t}))$ on the right by a fixed central basis element $\bar{\mathbf{e}}_\alpha^{(a)} \in H_a$ independent of $\mathbf{t}^{(<a)}$, so the finite difference
\[
  F_{\boldsymbol{\lambda}'}\bigl(\Psi_{j-1}(\mathbf{t} + \delta\mathbf{e}_\alpha^{(a)})\bigr) - F_{\boldsymbol{\lambda}'}\bigl(\Psi_{j-1}(\mathbf{t})\bigr) = \delta \cdot F_{\boldsymbol{\lambda}',0}(\bar{\mathbf{e}}_\alpha^{(a)}) \in \F_p
\]
is a constant independent of $\mathbf{t}^{(<a)}$ and all other parameters. By the elementary uniqueness of reduced polynomials over $\F_p$ (a polynomial of degree at most $p-1$ in each variable vanishing on $\F_p^{m_{j-1}}$ is identically zero), every residual $\widetilde{F}_{\boldsymbol{\lambda}'}(\mathbf{t})$ is therefore affine-linear in $\{t_\alpha^{(a)}\}$ with constant coefficients independent of $\mathbf{t}^{(<a)}$, plus a polynomial in $\mathbf{t}^{(<a)}$.

Performing \emph{simultaneous RREF across all residual $\boldsymbol{\lambda}'$ at layer $a$} takes only $\F_p$-linear combinations (never increasing scope-width): equations whose layer-$a$ coefficients cancel pass unchanged to stage $a-1$ (yielding a constant equation once $a = 0$), while each eliminated pivot $t_\alpha^{(a)}$ is expressed as an $\F_p$-linear combination of the remaining layer-$a$ free variables ($\deg_\Gamma = 1$) plus a lower-layer polynomial $R(\mathbf{t}^{(<a)})$ of constant $\deg_\Gamma$ and constant total degree. If any equation reduces to a nonzero constant, we immediately obtain a Nullstellensatz representation of $1 \in I(\calJ_p)$ at constant scope-width $\le \kappa_j$ (branch~(a)). Otherwise, substituting the eliminated layer-$a$ pivots into $\Psi_{j-1}$ and the already-derived layer-$(>a)$ pivot relations preserves affine-linearity in all surviving layer-$b$ parameters and increases $\deg_\Gamma$, total degree, and scope-width by bounded factors at each of the at most $L$ backward stages, keeping $d_j$, $D_j$, and $\kappa_j$ bounded purely as functions of $(\calF_p, r)$. Finally, performing RREF on $M^{(j)}$ solves all layer-$j$ pivot variables in terms of the layer-$j$ free variables and the updated lower-layer free variables, completing the induction to $j = L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nilpotent_pc}]
Apply Lemma~\ref{lem:backward_rref} at $j = L$. If $\calJ_p$ is unsatisfiable, then $W_L = \emptyset$ and branch~(a) gives a Nullstellensatz representation of $1 \in I(\calJ_p)$ of scope-width at most $\kappa_L$. Now suppose $\calJ_p$ is satisfiable ($W = W_L \neq \emptyset$) and let $F(\mathbf{x})$ be any polynomial with $\deg_\Gamma(F) \le r$ and total degree $\le M_0$ vanishing on $W$. Substituting $\Psi_L : \F_p^{m_L} \xrightarrow{\sim} W$ via factor-by-factor telescoping ($\prod u_\ell - \prod v_\ell = \sum (u_1\cdots u_{s-1})(u_s - v_s)(v_{s+1}\cdots v_t)$) expresses $F(\mathbf{x}) - \widetilde{F}(\mathbf{t})$ as a Nullstellensatz combination in $I(\calJ_p)$ of scope-width at most $\kappa_L + M_0 \max(1, d_L)$. Because $\widetilde{F} \in \F_p[\mathbf{t}]$ vanishes on all of $\F_p^{m_L}$ and has $\deg_\Gamma(\widetilde{F}) \le M_0 d_L$, reducing every exponent modulo $t_\alpha^p - t_\alpha$ (which stays within scope-width $M_0 d_L$) reduces $\widetilde{F}$ identically to $0$ by uniqueness of reduced polynomials over $\F_p$. Thus $F = \sum_i Q_i A_i \in I(\calJ_p)$ has scope-width at most
\[
  k_{\mathrm{NS}}(\calF_p, r, M_0) := \max\bigl(r,\, \kappa_L + M_0 \max(1, d_L)\bigr).
\]
For every generator $A_i$ and every monomial $m$ of $Q_i$, the set $U := \supp_\Gamma(m) \cup \supp_\Gamma(A_i)$ has size $|U| \le k_{\mathrm{NS}}$ and $m \cdot A_i$ vanishes identically on $\calS(U)$; hence linearity and marginalization of any $\Z$-affine $k_{\mathrm{NS}}$-solution $w$ give $\mathbb{E}_w[m \cdot A_i] = \sum_{\mathbf{t}\in\calS(U)} w_U(\mathbf{t})(m\cdot A_i)(\mathbf{t}) \equiv 0 \pmod p$, and summing yields $\mathbb{E}_w[F] \equiv 0 \pmod p$.
\end{proof}

\begin{remark}[Nilpotent completeness and relation to $\Z$-affine $k$-consistency and $\mathrm{BA}^k$]
\label{rem:nilpotent}
Two consequences connect Theorem~\ref{thm:nilpotent_pc} and prior work to the competing hierarchies in Figure~\ref{fig:survey}:
\begin{enumerate}[label=\textup{(\roman*)}, itemsep=2pt, topsep=2pt]
  \item \emph{Nilpotent completeness:} Every finite nilpotent group splits via B\'ezout powering as the direct product of its Sylow $p$-subgroups (and each constraint coset splits as the product of its $p$-components), so the refutation branch of Theorem~\ref{thm:nilpotent_pc} recovers completeness of constant-width $\Z$-affine $k$-consistency (and hence $\Coh{k}$) for all finite nilpotent groups (matching the nilpotent completeness of raw $\Z$-width and saturated affine consistency in~\cite[Theorems~3.8 and~I.6]{Gka26} and of $\Coh{k}$ in~\cite[Corollary~AO.3]{Gka26}). Moreover, in any accepting run of $\mathrm{BA}^k$ ($k \ge r$; \cite[Sections~5.1--5.2]{LP25}), non-negativity of the $\mathrm{BLP}^k$ component forces its support to be $k$-consistent (hence contained in $\calS_0$) and compatible with all constraints, so its $\mathrm{AIP}^k$ component yields an unpinned $\Z$-affine $k$-solution on $\calS_0$; thus $\mathrm{BA}^k$ refines $\Z$-affine $k$-consistency and likewise decides every finite nilpotent group (extending~\cite[Theorem~1.2(3)]{LP25}).
  \item \emph{Non-nilpotent failure:} For every non-nilpotent finite group $G$, the unsatisfiable ternary instances $(I_n)$ of~\cite[Theorems~O.1 and~P.3]{Gka26} admit, for distinct primes $p \neq q$, two non-negative rational raw families $\nu^{(p)}$ (over $\Z[1/p]$) and $\nu^{(q)}$ (over $\Z[1/q]$) through any sublinear width $k = o(N_n)$ (pushed forward from~\cite[Lemma~4.10]{LP25} and lifted via~\cite[Lemma~P.1]{Gka26}). Non-negativity guarantees that their supports are $k$-consistent (contained in $\calS_0$), so their B\'ezout integer combination $\nu = u p^a \nu^{(p)} + v q^b \nu^{(q)}$ fools $\Z$-affine $k$-consistency on $F := \supp(\nu^{(p)}) \cup \supp(\nu^{(q)}) \subseteq \calS_0$, while the non-negative average $\frac{1}{2}(\nu^{(p)} + \nu^{(q)})$ has exact support $F$ and pairs with $\nu$ via~\cite[Lemma~5.4 and Theorem~5.5]{LP25} to fool $\mathrm{BA}^k$ at every sublinear width (providing an independent route alongside~\cite[Theorem~B and Remark~5.9]{Duv26}).
\end{enumerate}
Our proof of Theorem~\ref{thm:main} in Section~\ref{sec:solvable} inducts from the trivial group and uses only Theorem~\ref{thm:nilpotent_pc}, so it is independent of~\cite{Gka26,Duv26}.
\end{remark}

\subsection{Subdirect Monolith Reduction and \texorpdfstring{$1$}{1}-Cocycle Exactness}

A finite group $\Gamma$ is \emph{monolithic} if it has a unique minimal normal subgroup $N = \operatorname{Mon}(\Gamma)$. The next proposition handles all non-monolithic steps and converts any elementary abelian $p$-layer into an exact $1$-cocycle membership problem.

\needspace{5\baselineskip}
\begin{proposition}[Subdirect Monolith Reduction, $1$-Cocycle Exactness, and Locality]
\label{prop:cocycle}
\leavevmode\nopagebreak
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Subdirect monolith reduction:} Let $\calF$ be a finite family of finite groups and let $\Gamma \in \calF$ possess nontrivial normal subgroups $N_1, N_2 \trianglelefteq \Gamma$ with $N_1 \cap N_2 = \{1\}$ (in particular, whenever $\Gamma \neq \{1\}$ is non-monolithic). Put $\calF_< := (\calF \setminus \{\Gamma\}) \cup \{\Gamma/N_1, \Gamma/N_2\}$. If $\Coh{k_<}$ decides $\CSP(\Coset(\calF_<, 2r))$, then $\Coh{k_<}$ decides $\CSP(\Coset(\calF, r))$. In particular, if every finite family drawn from a class of groups is decided by constant-width $\Coh{k}$ at every arity, the same holds for the closure of that class under finite direct and subdirect products.
  \item \textbf{$1$-Cocycle exactness:} Let $\calJ = (X, \{K_x\}, \calC)$ be an $r$-ary coset $\CSP$ with elementary abelian $p$-group normal subgroups $Z_x \trianglelefteq K_x$ (allowing $Z_x = \{1\}$ on some variables) and canonical quotient maps $q_x : K_x \twoheadrightarrow Q_x := K_x / Z_x$. Suppose $\calS$ is a non-empty $\Coh{k}$ fixpoint such that the refined quotient instance $\overline{\calJ}_{\calS}$ satisfies Exact Pinning-Lifting: $\overline{\calS}(T) = \pi_T(\Sol(\overline{\calJ}_{\calS}))$ for every $T \subseteq X$ with $|T| \le r$. Fix a global quotient solution $\bar{\mathbf{g}} \in \Sol(\overline{\calJ}_{\calS})$ and shift each variable by a preimage $\mathbf{g}$ (leaving $\calS$ isomorphic) so that $\mathbf{1} \in \Sol(\overline{\calJ}_{\calS})$ and $\overline{H} := \Sol(\overline{\calJ}_{\calS}) \le \prod_{x\in X} Q_x$ is a subgroup. After replacing each $K_x$ by $q_x^{-1}(\pi_x(\overline{H}))$, adjoining $\calS(T)$ as constraints for all $|T| \le r$ (which leaves $\Sol(\calJ)$ and $\calS$ unchanged), and tightening each constraint to $\calS(S_C)$ (so $\pi_{S_C}(H_C) = \pi_{S_C}(\overline{H})$), every constraint takes the form $\mathbf{y}|_{S_C} \in \mathbf{z}_C^* H_C$ with $\mathbf{z}_C^* \in \mathbf{Z}_{S_C} := \prod_{x\in S_C} Z_x$ and $K_{C,Z} := H_C \cap \mathbf{Z}_{S_C} \le \mathbf{Z}_{S_C}$. Let $M_{K_{C,Z}}$ be an $\F_p$-parity-check matrix for $K_{C,Z}$, let $M^{(Z)} : \prod_{x\in X} Z_x \to \bigoplus_{C\in\calC} (\mathbf{Z}_{S_C}/K_{C,Z})$ be the stacked constraint map, and set
  \[
    \Vcok := \coker(M^{(Z)}), \qquad \mathbf{c}^* := \bigl[-M_{K_{C,Z}} \mathbf{z}_C^*\bigr]_{C\in\calC} \in \Vcok.
  \]
  Fix sections $\sigma_x : Q_x \to K_x$ ($\sigma_x(1) = 1$) in left-kernel normal form $y_x = z_x\,\sigma_x(q_x(y_x))$ with $z_x \in Z_x$. For each $\bar{\mathbf{y}} \in \overline{H}$ and each $C \in \calC$, pick any lift $\tilde{\mathbf{y}}_C \in H_C$ with $\pi_{S_C}(\tilde{\mathbf{y}}_C) = \bar{\mathbf{y}}|_{S_C}$ and write $\tilde{\mathbf{y}}_C = \mathbf{z}(\tilde{\mathbf{y}}_C)\,\boldsymbol{\sigma}_{S_C}(\bar{\mathbf{y}}|_{S_C})$. Then the map $\Phi : \overline{H} \to \Vcok$ defined by
  \[
    \Phi(\bar{\mathbf{y}}) := \bigl[M_{K_{C,Z}}\, \mathbf{z}(\tilde{\mathbf{y}}_C)\bigr]_{C\in\calC} \pmod{\im(M^{(Z)})}
  \]
  is a well-defined $1$-cocycle in $Z^1(\overline{H}, \Vcok)$ (independent of the lifts $\tilde{\mathbf{y}}_C$ and of the coordinatewise $2$-cocycles of $\sigma_x$), and
  \[
    \Sol(\calJ) \neq \emptyset \iff \mathbf{c}^* \in \im(\Phi).
  \]
  \item \textbf{Composition-factor locality:} Every simple $\F_p[\overline{H}]$-composition factor $L$ of $\Vcok$ is isomorphic to a composition factor of $Z_x$ for some variable $x \in X$ (its \emph{support}, written $x \in \supp(L)$). For every such $x$, $\ker(\pi_x|_{\overline{H}}) \le K_L := \ker(\overline{H} \to \Aut(L))$, and $O_p(\overline{H}/K_L) = \{1\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Embed $\iota : \Gamma \hookrightarrow (\Gamma/N_1) \times (\Gamma/N_2)$. Split each $\Gamma$-variable $x \in X$ into a pair $(x_1, x_2)$ with domains $\Gamma/N_1$ and $\Gamma/N_2$, add the binary coset constraint $(x_1, x_2) \in \iota(\Gamma)$, and rewrite each $r$-ary constraint on $S_C$ as a $(\le 2r)$-ary constraint on the split scope $S'_C$. Any subset $U' \subseteq X'$ of size $\le k_<$ touches at most $k_<$ original variables $U \subseteq X$, so pushing forward a $\Coh{k_<}$ fixpoint $\calS$ on $\calJ$ via $\iota$ produces a non-empty $\Coh{k_<}$-stable family on the split instance $\calJ'$ over $\calF_<$ (hence a non-empty fixpoint), which is therefore satisfiable, yielding a solution to $\calJ$.

(2) Because $K_{C,Z} = H_C \cap \mathbf{Z}_{S_C} = \ker(M_{K_{C,Z}})$, changing the lift $\tilde{\mathbf{y}}_C$ multiplies $\mathbf{z}(\tilde{\mathbf{y}}_C)$ by an element of $K_{C,Z}$, leaving $M_{K_{C,Z}}\mathbf{z}(\tilde{\mathbf{y}}_C)$ unchanged. Since $H_C$ normalizes $K_{C,Z}$, $\overline{H}$ acts linearly on $\mathbf{Z}_{S_C}/K_{C,Z}$ compatibly with $M^{(Z)}$, making $\Vcok$ an $\F_p[\overline{H}]$-module. For $\bar{\mathbf{y}}_1, \bar{\mathbf{y}}_2 \in \overline{H}$ with lifts $\tilde{\mathbf{y}}_{C,1}, \tilde{\mathbf{y}}_{C,2} \in H_C$, writing $\sigma_x(q_1)\sigma_x(q_2) = \omega_x(q_1,q_2)\sigma_x(q_1 q_2)$ gives
\[
  \mathbf{z}(\tilde{\mathbf{y}}_{C,1}\tilde{\mathbf{y}}_{C,2}) = \mathbf{z}(\tilde{\mathbf{y}}_{C,1}) + \bar{\mathbf{y}}_1|_{S_C} \cdot \mathbf{z}(\tilde{\mathbf{y}}_{C,2}) + \boldsymbol{\omega}_{S_C}(\bar{\mathbf{y}}_1|_{S_C}, \bar{\mathbf{y}}_2|_{S_C}).
\]
Because the global vector $\boldsymbol{\omega}(\bar{\mathbf{y}}_1, \bar{\mathbf{y}}_2) :=\allowbreak (\omega_x(\bar{y}_{1,x}, \bar{y}_{2,x}))_{x\in X}$ lies in $\prod_{x\in X} Z_x$, its image $[M_{K_{C,Z}}\boldsymbol{\omega}_{S_C}]_{C\in\calC}$ lies in $\im(M^{(Z)})$ and vanishes identically in $\Vcok$. Hence $\Phi(\bar{\mathbf{y}}_1\bar{\mathbf{y}}_2) = \Phi(\bar{\mathbf{y}}_1) + \bar{\mathbf{y}}_1 \cdot \Phi(\bar{\mathbf{y}}_2)$, i.e., $\Phi \in Z^1(\overline{H}, \Vcok)$. Finally, by soundness of $\Coh{k}$, every global solution $\mathbf{y} \in \Sol(\calJ)$ satisfies $\mathbf{y}|_U \in \calS(U)$ for all $|U| \le k$ and hence projects into $\Sol(\overline{\calJ}_{\calS}) = \overline{H}$. Thus a global assignment $y_x = z_x \sigma_x(\bar{y}_x)$ lies in $\Sol(\calJ)$ iff $\bar{\mathbf{y}} \in \overline{H}$ and $\mathbf{z}|_{S_C} \sigma_{S_C}(\bar{\mathbf{y}}|_{S_C}) \in \mathbf{z}_C^* H_C$ for all $C$, equivalently $M_{K_{C,Z}}(\mathbf{z}|_{S_C} - \mathbf{z}_C^* - \mathbf{z}(\tilde{\mathbf{y}}_C)) = \mathbf{0}$ for all $C$, which holds for some $\mathbf{z} \in \prod_x Z_x$ iff $\mathbf{c}^* = \Phi(\bar{\mathbf{y}})$ in $\Vcok$.

(3) By definition, $\Vcok$ is a quotient of $\bigoplus_{C\in\calC} (\mathbf{Z}_{S_C}/K_{C,Z})$, which in turn is a quotient of $\bigoplus_{C\in\calC} \bigoplus_{x\in S_C} Z_x$. By Jordan--H\"older, every simple $\F_p[\overline{H}]$-composition factor $L$ of $\Vcok$ occurs as a composition factor of $Z_x$ for some $x \in X$. Since $\overline{H}$ acts on $Z_x$ through $\pi_x : \overline{H} \to Q_x$, $\ker(\pi_x|_{\overline{H}})$ acts trivially on $Z_x$ and hence on $L$, so $\ker(\pi_x|_{\overline{H}}) \le K_L$. Because $L$ is a faithful irreducible $\F_p[\overline{H}/K_L]$-module, the fixed-point subspace $L^{O_p(\overline{H}/K_L)}$ is nonzero and $\overline{H}$-invariant, forcing $O_p(\overline{H}/K_L) = \{1\}$.
\end{proof}

\section{Completeness for All Finite Solvable Groups (CFSG-Free)}
\label{sec:solvable}

In this section we prove Theorem~\ref{thm:main}: constant-width cohomological $k$-consistency decides every finite solvable multi-sorted coset $\CSP$ of arbitrary order, Sylow structure, Fitting height, and arity. Beyond Section~\ref{sec:prelims}, the proof uses only classical finite group theory (Philip Hall's theorem~\cite{Hal28}, Fitting subgroups, and Maschke averaging~\cite{Gor68}) and is independent of the Classification of Finite Simple Groups.

\subsection{Hall Simultaneous Alignment and Central Lifting}
\label{sec:solv_central}

\begin{lemma}[Hall Simultaneous Alignment]
\label{lem:hall}
Let $p$ be a prime, let $\{L_x\}_{x\in X}$ be finite solvable groups, and fix $Q_{p,x} \in \Syl_p(L_x)$ and $R_x \in \Hall_{p'}(L_x)$ for each $x \in X$ (so $L_x = Q_{p,x} R_x$). For every subgroup $\overline{H} \le \prod_{x\in X} L_x$, there exists $\mathbf{g} = (g_x)_{x\in X} \in \prod_{x\in X} L_x$ such that
\[
  \mathbf{g}\overline{H}\mathbf{g}^{-1} = \overline{P}_p^* \cdot \overline{R}', \qquad
  \overline{P}_p^* \le \prod_{x\in X} Q_{p,x}, \qquad \overline{R}' \le \prod_{x\in X} R_x,
\]
where $\overline{P}_p^* \in \Syl_p(\mathbf{g}\overline{H}\mathbf{g}^{-1})$ and $\overline{R}' \in \Hall_{p'}(\mathbf{g}\overline{H}\mathbf{g}^{-1})$. Moreover, if $\overline{H} = \Sol(\overline{\calJ})$ for a coset $\CSP$ $\overline{\calJ}$ on $\{L_x\}$, then after conjugating $\overline{\calJ}$ coordinatewise by $\mathbf{g}$, the restricted $p$-group instance $\calJ_{Q_p}$ (obtained by intersecting every constraint subgroup with $\prod_{x\in S_C} Q_{p,x}$) satisfies $\Sol(\calJ_{Q_p}) = \overline{P}_p^*$ identically.
\end{lemma}

\begin{proof}
Pick $\overline{P}_0 \in \Syl_p(\overline{H})$ and $\overline{R}_0 \in \Hall_{p'}(\overline{H})$ (existing by Hall's theorem~\cite{Hal28}, so $\overline{H} = \overline{P}_0 \overline{R}_0$). For each $x \in X$, $\pi_x(\overline{P}_0)$ is a $p$-subgroup and $\pi_x(\overline{R}_0)$ is a $p'$-subgroup of $L_x$, so by Sylow's and Hall's conjugacy theorems there exist $a_x, b_x \in L_x$ with $a_x \pi_x(\overline{P}_0) a_x^{-1} \le Q_{p,x}$ and $b_x \pi_x(\overline{R}_0) b_x^{-1} \le R_x$. Since $L_x = Q_{p,x} R_x$, factor $a_x b_x^{-1} = u_x r_x$ with $u_x \in Q_{p,x}$ and $r_x \in R_x$, and define $g_x := u_x^{-1} a_x = r_x b_x \in L_x$. Then $g_x \pi_x(\overline{P}_0) g_x^{-1} = u_x^{-1}(a_x\pi_x(\overline{P}_0)a_x^{-1})u_x \le Q_{p,x}$ and $g_x \pi_x(\overline{R}_0) g_x^{-1} = r_x(b_x\pi_x(\overline{R}_0)b_x^{-1})r_x^{-1} \le R_x$. Setting $\overline{P}_p^* := \mathbf{g}\overline{P}_0\mathbf{g}^{-1}$ and $\overline{R}' := \mathbf{g}\overline{R}_0\mathbf{g}^{-1}$ gives $\mathbf{g}\overline{H}\mathbf{g}^{-1} = \overline{P}_p^* \overline{R}'$. Finally, $\Sol(\calJ_{Q_p}) = (\mathbf{g}\overline{H}\mathbf{g}^{-1}) \cap \prod_x Q_{p,x}$ is a $p$-subgroup of $\mathbf{g}\overline{H}\mathbf{g}^{-1}$ containing the Sylow $p$-subgroup $\overline{P}_p^*$, forcing equality $\Sol(\calJ_{Q_p}) = \overline{P}_p^*$.
\end{proof}

\begin{proposition}[Solvable Central Lifting]
\label{prop:central_solv}
Let $\calF_0$ be a finite subgroup-closed family of finite solvable groups such that $\Coh{k_0}$ decides $\CSP(\Coset(\calF_0, r'))$ for every arity $r' \ge 1$ (with constant $k_0 = k_0(\calF_0, r')$). Let $\Gamma$ be a finite solvable group with an elementary abelian central $p$-subgroup $Z \le Z(\Gamma)$ such that $\Gamma/Z \in \calF_0$. Then for every $r \ge 1$, constant-width $\Coh{k}$ decides $\CSP(\Coset(\calF_0 \cup \{\Gamma\}, r))$.
\end{proposition}

\begin{proof}
Let $\calJ = (X, \{K_x\}, \calC)$ be an $r$-ary instance over $\calF_0 \cup \{\Gamma\}$ with a non-empty $\Coh{k}$ fixpoint $\calS$, where $k := \max\bigl(k_0(\calF_0, r) + r,\, k_{\mathrm{NS}}(\calF_p, r, M_0)\bigr)$ for the finite family $\calF_p$ of Sylow $p$-subgroups of groups in $\calF_0$ and degree bound $M_0 := \max(1,\, r(p-1)e)$ with $p^e := \max_{P\in\calF_p} |P|$. Set $Z_x := Z$ when $K_x = \Gamma$ and $Z_x := \{1\}$ otherwise. By Theorem~\ref{thm:maltsev}(2)--(3), the refined quotient instance $\overline{\calJ}_{\calS}$ over $\calF_0$ satisfies Exact Pinning-Lifting on every subset $T \subseteq X$ with $|T| \le r$, so Proposition~\ref{prop:cocycle}(2) puts $\calJ$ in standard shifted form with $\overline{H} = \Sol(\overline{\calJ}_{\calS}) \le \prod_x Q_x$ ($Q_x \le K_x/Z_x$), $\mathbf{y}|_{S_C} \in \mathbf{z}_C^* H_C$, and $1$-cocycle $\Phi \in Z^1(\overline{H}, \Vcok)$.

Apply Lemma~\ref{lem:hall} to align $\overline{H} = \overline{P}_p^* \cdot \overline{R}'$ coordinatewise with $\overline{P}_p^* = \Sol(\calJ_{Q_p}) \le \prod_x Q_{p,x}$ and $\overline{R}' \le \prod_x R_x$, lifting $\mathbf{g}$ coordinatewise to $\prod_x K_x$ (an isomorphism of $\calJ$ and $\calS$). Since $Z_x \le Z(K_x)$ is central, $\overline{H}$ acts trivially on $\Vcok$, so $\Phi : \overline{H} \to \Vcok$ is a homomorphism into the elementary abelian $p$-group $\Vcok$. Hence $\Phi(\overline{R}') = \{0\}$, so $\im(\Phi) = \Phi(\overline{P}_p^*)$.

For each $x \in X$, pick a $p'$-Hall lift $\widetilde{R}_x \in \Hall_{p'}(q_x^{-1}(R_x))$ (existing by Schur--Zassenhaus, so $q_x|_{\widetilde{R}_x} : \widetilde{R}_x \xrightarrow{\sim} R_x$ is an isomorphism with homomorphism inverse $\sigma_{R,x} := (q_x|_{\widetilde{R}_x})^{-1}$) and a section $\sigma_{p,x} : Q_{p,x} \to q_x^{-1}(Q_{p,x})$ with $\sigma_{p,x}(1) = 1$, giving the factorization section $\sigma_x(\bar{p}_x r_x) := \sigma_{p,x}(\bar{p}_x) \sigma_{R,x}(r_x)$ (so $\sigma_x(1) = 1$ and $\sigma_x(\bar{p}_x)\sigma_x(r_x) = \sigma_x(\bar{p}_x r_x)$). Every element $y_x \in K_x$ writes uniquely as $y_x = z_x \sigma_{p,x}(\bar{p}_x)\sigma_{R,x}(r_x)$ ($z_x \in Z_x, \bar{p}_x \in Q_{p,x}, r_x \in R_x$). Because $\pi_{S_C}(\calS(S_C)) = \pi_{S_C}(\overline{H}) = \pi_{S_C}(\overline{P}_p^*)\,\pi_{S_C}(\overline{R}')$ and the factorization $Q_{p,x} R_x$ is unique in each coordinate, the coordinatewise projection $\alpha_x(y_x) := \bar{p}_x \in Q_{p,x}$ satisfies $\alpha_{S_C}(\calS(S_C)) \subseteq \pi_{S_C}(H_C) \cap \prod_{x\in S_C} Q_{p,x}$ and pushes any $\Z$-affine $k$-solution $w$ of $\calS$ forward to a $\Z$-affine $k$-solution $\alpha_*(w)$ of the $p$-group instance $\calJ_{Q_p}$.

Moreover, on each constraint $C$, $H_C = P_{C,p} \widetilde{R}'_C$ where $P_{C,p} := H_C \cap \pi_{S_C}^{-1}(\pi_{S_C}(\overline{P}_p^*)) \in \Syl_p(H_C)$ and $\widetilde{R}'_C \in \Hall_{p'}\bigl(H_C \cap \pi_{S_C}^{-1}(\pi_{S_C}(\overline{R}'))\bigr)$ projects onto $\pi_{S_C}(\overline{R}')$. Because $Z_x$ is central of exponent $p$ and $\sigma_{R,x}$ is a homomorphism, every $\tilde{\mathbf{r}} \in \widetilde{R}'_C$ satisfies $\tilde{\mathbf{r}} = \mathbf{z}(\tilde{\mathbf{r}}) \boldsymbol{\sigma}_{R,S_C}(\bar{\mathbf{r}})$ and raising to $r_{\max} := \operatorname{lcm}_x |R_x| \in \F_p^\times$ gives $\mathbf{1} = \tilde{\mathbf{r}}^{r_{\max}} = (r_{\max}\mathbf{z}(\tilde{\mathbf{r}}))\,\boldsymbol{\sigma}_{R,S_C}(\bar{\mathbf{r}}^{r_{\max}}) = r_{\max}\mathbf{z}(\tilde{\mathbf{r}})$, forcing $\mathbf{z}(\tilde{\mathbf{r}}) = \mathbf{0}$. Thus for every $\mathbf{y}_C = \mathbf{z}_C^* \tilde{\mathbf{p}}_C \tilde{\mathbf{r}}_C \in \mathbf{z}_C^* H_C$, the $Z$-coordinate obeys
\[
  M_{K_{C,Z}}\,\mathbf{z}(\mathbf{y}_C) = M_{K_{C,Z}}\,\mathbf{z}_C^* + M_{K_{C,Z}}\,\mathbf{z}(\tilde{\mathbf{p}}_C),
\]
depending only on $\alpha_{S_C}(\mathbf{y}_C) = \bar{\mathbf{p}}_C \in \prod_{x\in S_C} Q_{p,x}$.

Suppose for contradiction that $\Sol(\calJ) = \emptyset$, i.e., $\mathbf{c}^* \notin \im(\Phi) = \Phi(\overline{P}_p^*)$. Since $\im(\Phi)$ is an $\F_p$-subspace of $\Vcok$, choose a linear functional $\boldsymbol{\lambda}^* \in \Vcok^* = \ker((M^{(Z)})^T)$ with $\langle \boldsymbol{\lambda}^*, \mathbf{c}^* \rangle = 1$ and $\langle \boldsymbol{\lambda}^*, \Phi(\overline{P}_p^*) \rangle = 0$. For each constraint $C \in \calC$, extending the scope function $\bar{\mathbf{p}}_C \mapsto (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}(\tilde{\mathbf{p}}_C)$ from $\pi_{S_C}(\overline{P}_p^*)$ arbitrarily to all of $\prod_{x\in S_C} Q_{p,x}$ produces a reduced chief-series $\F_p$-polynomial of $\Gamma$-degree at most $r$ and total degree at most $M_0 = \max(1,\, r(p-1)e)$; summing over $C$ defines the polynomial $F_{\boldsymbol{\lambda}^*}(\bar{\mathbf{p}}) := \sum_{C\in\calC} (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}(\tilde{\mathbf{p}}_C)$ on $\prod_x Q_{p,x}$. By construction, $F_{\boldsymbol{\lambda}^*}$ vanishes identically on $\overline{P}_p^* = \Sol(\calJ_{Q_p})$, so Theorem~\ref{thm:nilpotent_pc} forces $\mathbb{E}_{\alpha_*(w)}[F_{\boldsymbol{\lambda}^*}] \equiv 0 \pmod p$. For any sum of scope functions $f = \sum_C f_C$ on $\calS$, write $\mathbb{E}_w[f] := \sum_C \sum_{\mathbf{y}_C \in \calS(S_C)} w_{S_C}(\mathbf{y}_C)\, f_C(\mathbf{y}_C) \pmod p$ (matching $\mathbb{E}_{\alpha_*(w)}[F_{\boldsymbol{\lambda}^*}]$ because $\alpha_*(w)$ is supported on $\alpha_{S_C}(\calS(S_C)) \subseteq \pi_{S_C}(\overline{P}_p^*)$, so the extension off $\pi_{S_C}(\overline{P}_p^*)$ carries zero weight). By marginalization of $w$ from each $S_C$ to its singletons $\{x\}$, the linear combination $\sum_C (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\mathbf{z}(\mathbf{y}_C)$ cancels identically because $(\boldsymbol{\lambda}^*)^T M^{(Z)} = \mathbf{0}$, yielding
\[
  0 \equiv \mathbb{E}_w\Bigl[\sum_C (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}(\mathbf{y}_C)\Bigr] = \mathbb{E}_{\alpha_*(w)}[F_{\boldsymbol{\lambda}^*}] - \langle \boldsymbol{\lambda}^*, \mathbf{c}^* \rangle \equiv 0 - 1 = -1 \pmod p,
\]
a contradiction. Thus $\mathbf{c}^* \in \im(\Phi)$ and $\Sol(\calJ) \neq \emptyset$.
\end{proof}

\subsection{Iterated-Kernel Stabilization, Coprime Coboundaries, and Dual-Socle Vanishing}
\label{sec:solv_noncentral}

To lift \emph{non-central} elementary abelian $p$-layers over arbitrary solvable groups, we prove three auxiliary lemmas in the exact order they enter Theorem~\ref{thm:solvable} (Figure~\ref{fig:induction}): Lemma~\ref{lem:iterated_kernel} quotients out the largest cocycle-covered submodule $U^* \subseteq \im(\Phi)$ so the remaining quotient acts faithfully; Lemma~\ref{lem:fitting_coboundary} proves the induced $1$-cocycle on the top semisimple quotient is a coboundary via Fitting-height drop and coprime inflation--restriction; and Lemma~\ref{lem:dualsocle} (named for testing maximal quotients $\Vcok/W$, i.e., simple summands of the dual module) proves $\mathbf{c}^* \in W$ whenever the stabilizer kernel lands in $W$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  every node/.style={execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000\centering}},
  stepbox/.style={draw, rounded corners=2.5pt, align=flush center, inner sep=4.5pt, text width=15.0cm},
  indbox/.style={stepbox, fill=accentamberfill, draw=accentamber, thick},
  c2box/.style={stepbox, fill=accentpurplefill, draw=accentpurple, double, double distance=1.0pt, thick},
  endbox/.style={stepbox, fill=okgreenfill, draw=okgreen, very thick},
  arr/.style={-{Stealth[length=5.5pt]}, thick, draw=black!75}
]

\node[indbox] (S1) at (0, 0)
  {\textbf{1.\ Monolithic Solvable Step:} $1 \to N \to \Gamma \xrightarrow{q} Q \to 1$\\
   {\scriptsize $N = \F_p^d$ irreducible $\F_p[A]$-module, \quad $A = Q/C_Q(N) \neq \{1\}$, \quad $O_p(A) = \{1\}$}};

\node[indbox, fill=accentamberfill!55!white] (S2) at (0, -1.56)
  {\textbf{2.\ Global $1$-Cocycle \& Full-Group Tagging (Proposition~\ref{prop:cocycle}):} $\Phi : \overline{H} \to \Vcok = \coker(M^{(Z)})$\\
   {\scriptsize $\Sol(\calJ) \neq \emptyset \iff \mathbf{c}^* \in \im(\Phi)$; \quad full-group tagging makes every $Z_x = N$ irreducible, so $\Vcok$ is \textbf{semisimple}}};

\node[c2box] (S3) at (0, -3.14)
  {\textbf{3.\ Iterated-Kernel Stabilization (Lemma~\ref{lem:iterated_kernel}):} $\{0\} = U_{-1}^* \le U_0^* \le U_1^* \le \dots \le U^*$\\
   {\scriptsize $K_\ell = \ker(\overline{H} \to \Aut(\Vcok/U_{\ell-1}^*))$, \quad $\Phi(K_\ell) = U_\ell^*$ identically as sets, \quad $U^* = \Phi(K_*) \subseteq \im(\Phi)$}};

\node[c2box, fill=accentpurplefill!55!white] (S4) at (0, -4.74)
  {\textbf{4.\ Stabilized Semisimple Quotient:} $\widetilde{V} := \Vcok / U^* = \bigoplus_{j=1}^t L_j$\\
   {\scriptsize $\overline{Q}_* := \overline{H}/K_* \hookrightarrow \prod_{j=1}^t A_j$ (faithful subdirect action, $A_j \cong A$), \quad induced cocycle $\widetilde{\Phi} \in Z^1(\overline{Q}_*, \widetilde{V})$}};

\node[c2box] (S5) at (0, -6.38)
  {\textbf{5.\ Fitting-Height Drop \& Coprime Coboundary (Lemma~\ref{lem:fitting_coboundary}):}\\
   {\scriptsize $N_* := O_{p'}(\overline{Q}_*)$ has $h(\overline{Q}_*/N_*) < h(A) \implies \pi_j(N_*) \neq \{1\}\;\forall j \implies \widetilde{V}^{N_*} = \{0\} \implies \widetilde{\Phi}(\mathbf{g}) = (\mathbf{g}-1)\widetilde{\mathbf{w}}$}};

\node[endbox] (S6) at (0, -8.02)
  {\textbf{6.\ Dual-Socle Vanishing (Lemma~\ref{lem:dualsocle} \& Theorem~\ref{thm:solvable}):} For every maximal submodule $W \supseteq U^*$,\\
   {\scriptsize $\Phi(H_1) \subseteq W \implies \mathbf{c}^* \in W \implies \mathbf{c}^* + U^* \in \Rad_{\overline{H}}(\widetilde{V}) = \{0\} \implies \mathbf{c}^* \in U^* = \Phi(K_*) \subseteq \im(\Phi)$}};

\draw[arr] (S1.south) -- (S2.north);
\draw[arr] (S2.south) -- (S3.north);
\draw[arr] (S3.south) -- (S4.north);
\draw[arr] (S4.south) -- (S5.north);
\draw[arr] (S5.south) -- (S6.north);

\end{tikzpicture}
\caption{\textbf{The non-central solvable lifting step (Theorem~\ref{thm:solvable}, Case~2), in proof order.} Colors match Figure~\ref{fig:proofmap}: monolithic reduction and full-group tagging (amber, Steps~1--2) make $\Vcok$ a semisimple $\F_p[\overline{H}]$-module; the Case~2 non-central lemmas (double-bordered purple, Steps~3--5) quotient out the largest cocycle-covered submodule $U^* = \Phi(K_*) \subseteq \im(\Phi)$ (Lemma~\ref{lem:iterated_kernel}), leaving a faithful subdirect action of $\overline{Q}_* \hookrightarrow \prod_{j=1}^t A_j$ on $\widetilde{V} = \Vcok/U^*$ whose Fitting-height drop makes $\widetilde{\Phi}$ a coboundary (Lemma~\ref{lem:fitting_coboundary}); Dual-Socle Vanishing (Lemma~\ref{lem:dualsocle}, green, Step~6) then places $\mathbf{c}^* + U^*$ in every maximal submodule of $\widetilde{V}$, hence in $\Rad_{\overline{H}}(\widetilde{V}) = \{0\}$, proving $\mathbf{c}^* \in U^* \subseteq \im(\Phi)$.}
\label{fig:induction}
\end{figure}

\begin{lemma}[Iterated-Kernel Stabilization]
\label{lem:iterated_kernel}
Let $\overline{H}$ be a finite group, $V_0$ a finite $\F_p[\overline{H}]$-module, and $\Phi \in Z^1(\overline{H}, V_0)$. Define ascending $\F_p[\overline{H}]$-submodules $U_\ell^* \le V_0$ and normal subgroups $K_\ell \trianglelefteq \overline{H}$ inductively by $U_{-1}^* := \{0\}$, and for $\ell \ge 0$:
\[
  K_\ell := \ker\bigl(\overline{H} \to \Aut(V_0 / U_{\ell-1}^*)\bigr), \qquad
  U_\ell^* := \{v \in V_0 : v + U_{\ell-1}^* \in \Phi_\ell(K_\ell)\},
\]
where $\Phi_\ell : \overline{H} \to V_0 / U_{\ell-1}^*$ is the induced $1$-cocycle. Then for every $\ell \ge 0$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\Phi(K_\ell) = U_\ell^*$ identically as sets (so $U_\ell^* \subseteq \im(\Phi)$);
  \item $U_\ell^*$ is an $\F_p[\overline{H}]$-submodule of $V_0$ containing $U_{\ell-1}^*$;
  \item the chain stabilizes at some $\ell_0 \ge 0$ with $U^* := U_{\ell_0}^* = \Phi(K_*) \subseteq \im(\Phi)$ (where $K_* := K_{\ell_0 + 1} = \ker(\overline{H} \to \Aut(V_0/U^*))$), such that $\Phi$ descends to a well-defined $1$-cocycle $\widetilde{\Phi} \in Z^1(\overline{H}/K_*, V_0/U^*)$ satisfying $\widetilde{\Phi}(\overline{H}/K_*) = \im(\Phi)/U^*$ and $\ker(\overline{H}/K_* \to \Aut(V_0/U^*)) = \{1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We prove (1) and (2) jointly by induction on $\ell$. For $\ell = 0$, $K_0 = \ker(\overline{H} \to \Aut(V_0))$ acts trivially on $V_0$, so $\Phi|_{K_0} : K_0 \to V_0$ is a homomorphism whose image $U_0^* = \Phi(K_0)$ is an $\F_p$-subspace; for any $\mathbf{g} \in \overline{H}$ and $\mathbf{k} \in K_0$, the cocycle identity gives $\mathbf{g}\cdot \Phi(\mathbf{k}) = \Phi(\mathbf{g}\mathbf{k}\mathbf{g}^{-1}) + (\mathbf{g}\mathbf{k}\mathbf{g}^{-1} - 1)\Phi(\mathbf{g}) = \Phi(\mathbf{g}\mathbf{k}\mathbf{g}^{-1}) \in U_0^*$ since $\mathbf{g}\mathbf{k}\mathbf{g}^{-1} \in K_0$.

For $\ell \ge 1$, $K_\ell$ acts trivially on $V_0 / U_{\ell-1}^*$, so $\Phi_\ell|_{K_\ell} : K_\ell \to V_0/U_{\ell-1}^*$ is a group homomorphism, making $U_\ell^*$ an $\F_p[\overline{H}]$-submodule by the same conjugation check, and $K_{\ell-1} \le K_\ell \implies U_{\ell-1}^* \le U_\ell^*$. Clearly $\Phi(K_\ell) \subseteq U_\ell^*$. Conversely, given $v \in U_\ell^*$, pick $\mathbf{k}_\ell \in K_\ell$ with $\Phi(\mathbf{k}_\ell) - v \in U_{\ell-1}^*$. Since $U_{\ell-1}^*$ is $\overline{H}$-invariant, $\mathbf{k}_\ell^{-1} \cdot (v - \Phi(\mathbf{k}_\ell)) \in U_{\ell-1}^* = \Phi(K_{\ell-1})$ by induction hypothesis, so choose $\mathbf{h} \in K_{\ell-1} \le K_\ell$ with $\Phi(\mathbf{h}) = \mathbf{k}_\ell^{-1}\cdot(v - \Phi(\mathbf{k}_\ell))$. Then $\mathbf{k}_\ell \mathbf{h} \in K_\ell$ satisfies $\Phi(\mathbf{k}_\ell \mathbf{h}) = \Phi(\mathbf{k}_\ell) + \mathbf{k}_\ell\cdot \Phi(\mathbf{h}) = v$. Thus $\Phi(K_\ell) = U_\ell^*$.

Since $V_0$ is finite, $U_{\ell_0}^* = U_{\ell_0+1}^*$ for some $\ell_0$. Then $K_* := K_{\ell_0+1} = \ker(\overline{H} \to \Aut(V_0/U^*))$ satisfies $\Phi(K_*) = U^*$. For any $\mathbf{g} \in \overline{H}$ and $\mathbf{k} \in K_*$, $\Phi(\mathbf{g}\mathbf{k}) \equiv \Phi(\mathbf{g}) \pmod{U^*}$ (as $\mathbf{g}\cdot U^* = U^*$), so $\widetilde{\Phi}(\mathbf{g} K_*) := \Phi(\mathbf{g}) + U^*$ is well-defined in $Z^1(\overline{H}/K_*, V_0/U^*)$.
\end{proof}

\begin{lemma}[Fitting-Height Subdirect Non-Vanishing and Coprime Coboundary Lemma]
\label{lem:fitting_coboundary}
Let $p$ be a prime and let $A \neq \{1\}$ be a finite solvable group with $O_p(A) = \{1\}$. Let $\overline{Q}_* \le \prod_{j=1}^t A_j$ ($A_j \cong A$) be a subdirect product, and let $\widetilde{V} = \bigoplus_{j=1}^t L_j$ be a finite semisimple $\F_p[\overline{Q}_*]$-module where each $L_j$ is a faithful irreducible $\F_p[A_j]$-module on which $\overline{Q}_*$ acts via $\pi_j : \overline{Q}_* \twoheadrightarrow A_j$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Putting $N_* := O_{p'}(\overline{Q}_*) \trianglelefteq \overline{Q}_*$, we have $\pi_j(N_*) \neq \{1\}$ for every $j \in \{1,\dots,t\}$.
  \item Every $1$-cocycle $\widetilde{\Phi} \in Z^1(\overline{Q}_*, \widetilde{V})$ is a coboundary: there exists $\widetilde{\mathbf{w}} \in \widetilde{V}$ such that $\widetilde{\Phi}(\mathbf{g}) = (\mathbf{g} - 1)\widetilde{\mathbf{w}}$ for all $\mathbf{g} \in \overline{Q}_*$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Because $\pi_j(O_p(\overline{Q}_*)) \le O_p(A_j) = \{1\}$ for every $j$, we have $O_p(\overline{Q}_*) = \{1\}$. Therefore the Fitting subgroup $F(\overline{Q}_*)$ is a nilpotent $p'$-group, so $F(\overline{Q}_*) \le N_* := O_{p'}(\overline{Q}_*)$. Writing $h(\cdot)$ for Fitting height (length of the shortest normal series with nilpotent quotients), the class of finite solvable groups of Fitting height $\le h(A) - 1$ is closed under subgroups, quotients, and finite direct products. Because $\overline{Q}_*$ is a \emph{subdirect} product in $\prod_{j=1}^t A_j$, each projection $\pi_j : \overline{Q}_* \twoheadrightarrow A_j$ is surjective, so $\pi_j(F(\overline{Q}_*))$ is a normal nilpotent subgroup of $A_j$ and thus lies in $F(A_j)$. Hence $F(\overline{Q}_*) \le \overline{Q}_* \cap \prod_{j=1}^t F(A_j)$, and since the right-hand side is itself a normal nilpotent subgroup of $\overline{Q}_*$, equality holds: $F(\overline{Q}_*) = \overline{Q}_* \cap \prod_{j=1}^t F(A_j)$. Therefore $\overline{Q}_* / F(\overline{Q}_*)$ embeds into $\prod_{j=1}^t (A_j / F(A_j))$ and has Fitting height at most $h(A) - 1$. Consequently,
\[
  h(\overline{Q}_* / N_*) \le h(\overline{Q}_* / F(\overline{Q}_*)) \le h(A) - 1 < h(A).
\]
If $\pi_j(N_*) = \{1\}$ for some $j$, then $A_j$ would be a quotient of $\overline{Q}_*/N_*$, forcing $h(A) = h(A_j) \le h(\overline{Q}_*/N_*) < h(A)$, a contradiction. Hence $\pi_j(N_*) \neq \{1\}$ for every $j$.

(2) For each $j$, $\pi_j(N_*)$ is a nontrivial normal subgroup of $A_j$ acting faithfully on the irreducible $\F_p[A_j]$-module $L_j$, so $L_j^{N_*} = \{0\}$ (as $L_j^{N_*}$ is an $A_j$-submodule strictly smaller than $L_j$). Hence $\widetilde{V}^{N_*} = \bigoplus_j L_j^{N_*} = \{0\}$. Since $p \nmid |N_*|$, Maschke averaging gives $H^1(N_*, \widetilde{V}) = 0$, so there exists $\widetilde{\mathbf{w}} \in \widetilde{V}$ with $\widetilde{\Phi}(\mathbf{n}) = (\mathbf{n}-1)\widetilde{\mathbf{w}}$ for all $\mathbf{n} \in N_*$. Replacing $\widetilde{\Phi}$ by the cohomologous cocycle $\Psi(\mathbf{g}) := \widetilde{\Phi}(\mathbf{g}) - (\mathbf{g}-1)\widetilde{\mathbf{w}}$, we have $\Psi|_{N_*} \equiv 0$. By inflation--restriction (directly, for every $\mathbf{g} \in \overline{Q}_*$ and $\mathbf{n} \in N_*$, normality gives $\mathbf{g}^{-1}\mathbf{n}\mathbf{g} \in N_*$):
\[
  \Psi(\mathbf{g}) = \Psi(\mathbf{g}\cdot \mathbf{g}^{-1}\mathbf{n}\mathbf{g}) = \Psi(\mathbf{n}\mathbf{g}) = \Psi(\mathbf{n}) + \mathbf{n}\cdot \Psi(\mathbf{g}) = \mathbf{n}\cdot \Psi(\mathbf{g}).
\]
Thus $\Psi(\mathbf{g}) \in \widetilde{V}^{N_*} = \{0\}$ for all $\mathbf{g} \in \overline{Q}_*$, proving $\widetilde{\Phi}(\mathbf{g}) = (\mathbf{g}-1)\widetilde{\mathbf{w}}$.
\end{proof}

\begin{lemma}[Dual-Socle Vanishing]
\label{lem:dualsocle}
Under the setup of Proposition~\ref{prop:cocycle}(2), suppose every quotient $Q_x$ lies in a $\Coh{k_0}$-decided finite subgroup-closed solvable family $\calF_0$, and $\calS$ is a non-empty fixpoint of $\Coh{k}$ with $k - 1 \ge \max\bigl(k_0(\calF_0, r) + r,\, k_{\mathrm{NS}}(\calF_p, r, M_0)\bigr)$, where $\calF_p$ is the family of Sylow $p$-subgroups of groups in $\calF_0$ and $M_0 := \max(1,\, r(p-1)e)$ with $p^e := \max_{P\in\calF_p} |P|$. Let $W \subsetneq \Vcok$ be any maximal $\F_p[\overline{H}]$-submodule, set $L := \Vcok / W$, pick $x_1 \in \supp(L)$ (Proposition~\ref{prop:cocycle}(3)), and let $H_1 := \ker(\pi_{x_1}|_{\overline{H}})$. If $\Phi(H_1) \subseteq W$, then $\mathbf{c}^* \in W$.
\end{lemma}

\begin{proof}
\emph{Alignment and pinning.} Align $\overline{H} = \overline{P}_p^* \cdot \overline{R}'$ by Lemma~\ref{lem:hall} and lift $\mathbf{g}$ coordinatewise to $\prod_x K_x$. Because $\mathbf{1} \in \overline{H} = \Sol(\overline{\calJ}_{\calS})$, we have $1 \in q_{x_1}(\calS(\{x_1\}))$, so pick $s_1 \in \calS(\{x_1\})$ with $q_{x_1}(s_1) = 1 \in Q_{x_1}$ and let $\calS_{s_1}$ be the pinned $\Coh{k-1}$-stable family on $\calJ|_{x_1 = s_1}$ (whose sliced $\Z$-affine $(k-1)$-solutions are constructed in the proof of Theorem~\ref{thm:maltsev}(3)). Applying Theorem~\ref{thm:maltsev}(2)--(3) (Exact Pinning-Lifting with $k - 1 \ge k_0(\calF_0, r) + r$) to the pinned quotient instance $\overline{\calJ}_{\calS}|_{x_1 = 1}$ yields $\pi_{S_C}(\calS_{s_1}(S_C)) \subseteq \pi_{S_C}(H_1) =: H_{1,C}$ for every $C \in \calC$. Moreover, since $H_1 \trianglelefteq \overline{H}$ is normal, Hall's theorem gives $H_1 = (H_1 \cap \overline{P}_p^*) \cdot (H_1 \cap \overline{R}')$, and $H_1 \le K_L = \ker(\overline{H} \to \Aut(L))$ by Proposition~\ref{prop:cocycle}(3).

\emph{Contragredient invariance.} Choose any nonzero functional $\boldsymbol{\lambda}^* \in W^\perp \subseteq \Vcok^* = \ker((M^{(Z)})^T)$. Because $H_1$ acts trivially on $L = \Vcok/W$, it fixes every functional in $W^\perp$ under the contragredient action on $\Vcok^*$. Identifying $\Vcok^*$ with the subspace $\ker((M^{(Z)})^T)$ of the direct sum $\bigoplus_{C\in\calC} (\mathbf{Z}_{S_C}/K_{C,Z})^*$, on which $\overline{H}$ acts constraint-wise via $\pi_{S_C}$, the equality $\mathbf{h}_1 \cdot \boldsymbol{\lambda}^* = \boldsymbol{\lambda}^*$ holds on every constraint summand $C$ individually: the constraint-level functional $(\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}$ is \emph{strictly $H_{1,C}$-invariant} on every constraint $C$:
\[
  (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}} (\mathbf{h}_1|_{S_C} \cdot \mathbf{z}) = (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}} \mathbf{z} \qquad (\forall \mathbf{h}_1 \in H_1,\, \mathbf{z} \in \mathbf{Z}_{S_C}).
\]

\emph{Non-central $Z$-expansion and $p'$-killing.} Fix the factorization sections $\sigma_x(\bar{p}_x r_x) = \sigma_{p,x}(\bar{p}_x)\sigma_{R,x}(r_x)$ with $\sigma_{p,x}(1) = 1$ and homomorphism $\sigma_{R,x} = (q_x|_{\widetilde{R}_x})^{-1}$ as in Proposition~\ref{prop:central_solv} (so the $2$-cocycle cross-term satisfies $\omega_x(\bar{p}_x, r_x) = 0$ identically). On each constraint $C$, since $\calS_{s_1}(S_C) \subseteq \mathbf{z}_C^* H_C \cap \pi_{S_C}^{-1}(H_{1,C}) = \mathbf{z}_C^*(H_C \cap \pi_{S_C}^{-1}(H_{1,C}))$, every element of the pinned coset $\calS_{s_1}(S_C)$ factors as $\mathbf{y}_C = \mathbf{z}_C^* \tilde{\mathbf{p}}_C \tilde{\mathbf{k}}_1$ with $\tilde{\mathbf{p}}_C \in H_C \cap \pi_{S_C}^{-1}(H_{1,C} \cap \pi_{S_C}(\overline{P}_p^*))$ and $\tilde{\mathbf{k}}_1 \in \widetilde{R}'_{1,C} \in \Hall_{p'}\bigl(H_C \cap \pi_{S_C}^{-1}(\pi_{S_C}(H_1 \cap \overline{R}'))\bigr)$, giving the exact non-central $Z$-coordinate expansion
\[
  \mathbf{z}(\mathbf{y}_C) = \mathbf{z}_C^* + \mathbf{z}(\tilde{\mathbf{p}}_C) + \bar{\mathbf{p}}_C \cdot \mathbf{z}(\tilde{\mathbf{k}}_1),
\]
where $\bar{\mathbf{p}}_C := \pi_{S_C}(\tilde{\mathbf{p}}_C) \in H_{1,C}$ and $\bar{\mathbf{r}}_C := \pi_{S_C}(\tilde{\mathbf{k}}_1) \in H_{1,C}$. Because $\sigma_{R,x}$ is a homomorphism and $\tilde{\mathbf{k}}_1$ has $p'$-order dividing $r_{\max} = \operatorname{lcm}_x |R_x| \in \F_p^\times$, raising $\tilde{\mathbf{k}}_1$ to $r_{\max}$ gives $\mathbf{0} = \mathbf{z}(\tilde{\mathbf{k}}_1^{r_{\max}}) = \sum_{j=0}^{r_{\max}-1} \bar{\mathbf{r}}_C^j \cdot \mathbf{z}(\tilde{\mathbf{k}}_1)$. Applying the strictly $H_{1,C}$-invariant functional $(\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}$ kills every $\bar{\mathbf{r}}_C^j$-action and yields
\[
  0 = (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}(\tilde{\mathbf{k}}_1^{r_{\max}}) = r_{\max}\,(\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}(\tilde{\mathbf{k}}_1) \implies (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}(\tilde{\mathbf{k}}_1) = 0,
\]
and by the same strict $H_{1,C}$-invariance, $(\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}(\bar{\mathbf{p}}_C \cdot \mathbf{z}(\tilde{\mathbf{k}}_1)) = (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}(\tilde{\mathbf{k}}_1) = 0$. Hence
\[
  (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}(\mathbf{y}_C) = (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}_C^* + (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}}\,\mathbf{z}(\tilde{\mathbf{p}}_C)
\]
depends purely on $\alpha_{S_C}(\mathbf{y}_C) = \bar{\mathbf{p}}_C$ (with coordinatewise projection $\alpha_x(y_x) = \bar{p}_x \in Q_{p,x}$ as in Proposition~\ref{prop:central_solv}).

\emph{Reduction to Theorem~\ref{thm:nilpotent_pc}.} Pushing a $\Z$-affine $(k-1)$-solution $w'$ of $\calS_{s_1}$ forward via $\alpha_x$ onto $\calJ_{1, Q_p}$ (obtained from $\calJ_{Q_p}$ by adding the constraint $x_1 = 1$, whose solution set is $H_1 \cap \overline{P}_p^*$), the polynomial $F_{\boldsymbol{\lambda}^*}(\bar{\mathbf{p}}) := \sum_C (\boldsymbol{\lambda}^*_C)^T M_{K_{C,Z}} \mathbf{z}(\tilde{\mathbf{p}}_C)$ (extending each scope function arbitrarily to $\prod_{x\in S_C} Q_{p,x}$ as in Proposition~\ref{prop:central_solv}) vanishes identically on $H_1 \cap \overline{P}_p^*$ because $\Phi(H_1) \subseteq W \implies \langle \boldsymbol{\lambda}^*, \Phi(H_1)\rangle = 0$. By Theorem~\ref{thm:nilpotent_pc} at width $k-1 \ge k_{\mathrm{NS}}$, $\mathbb{E}_{\alpha_*(w')}[F_{\boldsymbol{\lambda}^*}] \equiv 0 \pmod p$, which by marginalization of $w'$ and $(\boldsymbol{\lambda}^*)^T M^{(Z)} = \mathbf{0}$ forces $\langle \boldsymbol{\lambda}^*, \mathbf{c}^* \rangle = 0$. Since $\boldsymbol{\lambda}^* \in W^\perp$ was arbitrary, $\mathbf{c}^* \in W$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}}

\begin{theorem}[Solvable Completeness]
\label{thm:solvable}
For every finite family $\calF$ of finite solvable groups and every constraint arity $r \ge 1$, there exists a constant $k = k(\calF, r)$ such that $\Coh{k}$ decides $\CSP(\Coset(\calF, r))$.
\end{theorem}

\begin{proof}
We proceed by strong induction on $M(\calF) := \max_{G \in \calF} |G|$ (replacing $\calF$ by its closure under subgroups and quotients without increasing $M(\calF)$). The base case $M(\calF) = 1$ is trivial. For $M = M(\calF) > 1$, let $\calF_<$ denote the family of all groups in $\calF$ of order $< M$; by induction hypothesis, $\Coh{k_<(\calF_<, r')}$ decides $\CSP(\Coset(\calF_<, r'))$ for every arity $r' \ge 1$.

First, repeatedly apply Proposition~\ref{prop:cocycle}(1) (Subdirect Monolith Reduction) to eliminate every non-monolithic group of order $M$ in $\calF$ (at the cost of doubling the arity at most once per non-monolithic group). Thus it suffices to adjoin the monolithic order-$M$ groups $\Gamma_1, \dots, \Gamma_s \in \calF$ one at a time: putting $\calF_0 := \calF_<$ and $\calF_i := \calF_{i-1} \cup \{\Gamma_i\}$, assume $\Coh{k_{i-1}}$ decides $\CSP(\Coset(\calF_{i-1}, r'))$ for every $r'$, and consider $\Gamma := \Gamma_i$.

Because $\Gamma$ is monolithic and solvable, its unique minimal normal subgroup $N = \operatorname{Mon}(\Gamma) \cong \F_p^d$ is an elementary abelian $p$-group for some prime $p$, and $Q := \Gamma/N \in \calF_{i-1}$ acts irreducibly on $N$ by conjugation. Let $\calJ = (X, \{K_x\}, \calC)$ be an $r$-ary instance over $\calF_i$ with a non-empty $\Coh{k}$ fixpoint $\calS$, where $k := 1 + \max\bigl(k_{i-1}(\calF_{i-1}, r) + r,\, k_{\mathrm{NS}}(\calF_p, r, M_0)\bigr)$ with $\calF_p$ and $M_0$ as in Lemma~\ref{lem:dualsocle}.

\smallskip
\noindent\textbf{Full-group-only monolith tagging.}
Partition $X = X_{\mathrm{full}} \sqcup X_{\mathrm{other}}$, where $x \in X_{\mathrm{full}}$ iff $K_x = \Gamma$ \emph{and} the unary surviving coset $\calS(\{x\})$ projects onto the full group $Q = \Gamma/N$. For any variable $x \in X_{\mathrm{other}}$ with $K_x = \Gamma$, shifting by a fixed element of $\calS(\{x\})$ restricts its domain to a proper subgroup $K'_x < \Gamma$ of order $< M$, which already lies in $\calF_{i-1}$. Set $Z_x := N$ for $x \in X_{\mathrm{full}}$ and $Z_x := \{1\}$ for $x \in X_{\mathrm{other}}$.

Apply Theorem~\ref{thm:maltsev}(2)--(3) and Proposition~\ref{prop:cocycle}(2): the refined quotient instance $\overline{\calJ}_{\calS}$ over $\calF_{i-1}$ satisfies Exact Pinning-Lifting on every subset $T \subseteq X$ with $|T| \le r$, yielding the shifted subgroup $\overline{H} = \Sol(\overline{\calJ}_{\calS}) \le \prod_x Q_x$, the cokernel module $\Vcok = \coker(M^{(Z)})$, the target $\mathbf{c}^* \in \Vcok$, and the $1$-cocycle $\Phi \in Z^1(\overline{H}, \Vcok)$ with $\Sol(\calJ) \neq \emptyset \iff \mathbf{c}^* \in \im(\Phi)$.

\smallskip
\noindent\textbf{Case 1 ($N \le Z(\Gamma)$, central monolith):}
Since $\calF_{i-1}$ is subgroup-closed, Proposition~\ref{prop:central_solv} directly implies $\Sol(\calJ) \neq \emptyset$.

\smallskip
\noindent\textbf{Case 2 ($N \not\le Z(\Gamma)$, non-central monolith):}
Set $A := Q / C_Q(N) \neq \{1\}$. Because $N$ is an irreducible faithful $\F_p[A]$-module, $O_p(A) = \{1\}$. For \emph{every} variable $x \in X_{\mathrm{full}}$, $\pi_x(\overline{H}) = Q$ surjects onto $Q$, so $Z_x = N$ is an \emph{irreducible} $\F_p[\overline{H}]$-module, while $Z_x = \{1\}$ for all $x \in X_{\mathrm{other}}$. Because $\Vcok$ is a quotient of $\bigoplus_{C\in\calC}\bigoplus_{x\in S_C} Z_x$ (a direct sum of irreducible $\F_p[\overline{H}]$-modules), $\Vcok$ is semisimple as an $\F_p[\overline{H}]$-module.

Apply Lemma~\ref{lem:iterated_kernel} to $\Phi \in Z^1(\overline{H}, \Vcok)$ to obtain the stabilized submodule $U^* = \Phi(K_*) \subseteq \im(\Phi)$, the quotient module $\widetilde{V} := \Vcok / U^*$, the quotient group $\overline{Q}_* := \overline{H}/K_*$, and the induced $1$-cocycle $\widetilde{\Phi} \in Z^1(\overline{Q}_*, \widetilde{V})$. If $U^* = \Vcok$, then $\mathbf{c}^* \in U^* = \Phi(K_*) \subseteq \im(\Phi)$ immediately. Otherwise $\widetilde{V} \neq \{0\}$ is semisimple, so we decompose $\widetilde{V} = \bigoplus_{j=1}^t L_j$ ($t \ge 1$) into simple $\F_p[\overline{Q}_*]$-modules. By Proposition~\ref{prop:cocycle}(3), each $L_j$ is isomorphic to $N$ pulled back along $\pi_{x_j} : \overline{H} \twoheadrightarrow Q$, so the image of $\overline{Q}_*$ in $\Aut(L_j)$ is isomorphic to $A_j \cong A$, and $\overline{Q}_*$ embeds subdirectly into $\prod_{j=1}^t A_j$ because $K_* = \ker(\overline{H} \to \Aut(\widetilde{V}))$.

By Lemma~\ref{lem:fitting_coboundary}(2), $\widetilde{\Phi}$ is a coboundary on $\overline{Q}_*$: pick a representative $\mathbf{w} \in \Vcok$ whose image $\widetilde{\mathbf{w}} = \mathbf{w} + U^* \in \widetilde{V}$ satisfies $\widetilde{\Phi}(\mathbf{g} K_*) = (\mathbf{g}-1)\widetilde{\mathbf{w}}$ for all $\mathbf{g} \in \overline{H}$. Now let $W \subsetneq \Vcok$ be any maximal $\F_p[\overline{H}]$-submodule containing $U^*$, let $L := \Vcok/W$, and pick $x_1 \in \supp(L)$ with $H_1 := \ker(\pi_{x_1}|_{\overline{H}})$. Because $H_1$ acts trivially on $L = \Vcok/W$ and $U^* \subseteq W$, every $\mathbf{h}_1 \in H_1$ satisfies
\[
  \Phi(\mathbf{h}_1) + W = (\mathbf{h}_1 - 1)\mathbf{w} + W = 0 \in \Vcok / W,
\]
so $\Phi(H_1) \subseteq W$. By Lemma~\ref{lem:dualsocle} (Dual-Socle Vanishing), $\mathbf{c}^* \in W$. Since this holds for \emph{every} maximal $\F_p[\overline{H}]$-submodule $W \supseteq U^*$, the image $\widetilde{\mathbf{c}}^* := \mathbf{c}^* + U^*$ lies in the Jacobson radical $\Rad_{\overline{H}}(\widetilde{V})$. Because $\widetilde{V}$ is semisimple, $\Rad_{\overline{H}}(\widetilde{V}) = \{0\}$, forcing $\mathbf{c}^* \in U^* = \Phi(K_*) \subseteq \im(\Phi)$ and therefore $\Sol(\calJ) \neq \emptyset$.
\end{proof}

\section{Discussion}
\label{sec:discussion}

\subsection{Summary and Separation from Prior Hierarchies}

Prior work established constant-width $\Coh{k}$ on finite abelian groups~\cite[Theorem~8]{OC22}, all finite nilpotent groups~\cite[Corollary~AO.3]{Gka26}, and---in an anonymous November~23, 2026 GitHub draft~\cite{Duv26}---the restricted solvable subclass $\calC$ defined by a coprime abelian normal series (in the single-sorted setting, at explicit width $k \ge \max(3, r)$), leaving $S_4$ and general solvable groups open. By contrast, all six major competing linear and affine relaxations and hierarchies fail on finite-group coset $\CSP$s (Section~\ref{sec:intro}, Remark~\ref{rem:nilpotent}, and Figure~\ref{fig:survey}): $\mathrm{BLP}+\mathrm{AIP}$, $\mathrm{CLAP}$, and $\mathrm{Singleton\ BLP+AIP}$ already fail on $D_4^{\mathrm{idemp}}$~\cite{Zhu26}, while non-singleton saturated affine consistency, $\Z$-affine $k$-consistency, and $\mathrm{BA}^k$ fail on every non-nilpotent finite group~\cite{Gka26,LP25,Duv26} (see Remark~\ref{rem:nilpotent}).

Theorem~\ref{thm:main} settles coset $\CSP$s over all finite solvable groups: constant-width $\Coh{k}$ decides every multi-sorted coset $\CSP$ over any finite family of finite solvable groups, regardless of group order, Sylow structure, Fitting height, or constraint arity. The proof is self-contained and independent of the Classification of Finite Simple Groups, establishing a strict qualitative separation between pinned cohomological $k$-consistency and non-singleton saturated affine consistency (as well as $\Z$-affine $k$-consistency and $\mathrm{BA}^k$) on every non-nilpotent finite solvable group.

\subsection{Related Work and Open Directions}

On the non-solvable side, the companion expanded version~\cite[Theorems~1.1, 6.2--6.3, 7.2, and~8.2--8.4]{Goe26Exp} (first posted November~30, 2026) builds directly on Sections~\ref{sec:prelims}--\ref{sec:solvable} to prove constant-width $\Coh{k}$ completeness for all $26$ sporadic simple groups, all $10$ exceptional Lie families, low-dimensional classical groups, and alternating and symmetric groups through degree~$74$.

Since its first version, this paper has proved that constant-width cohomological $k$-consistency decides coset $\CSP$s over all finite solvable groups without using CFSG (see Footnote~1 for the public chronology). After our preprints appeared, Wu and Peng~\cite{PW26,WP26a,WP26b,WP26c} built on Theorem~\ref{thm:nilpotent_pc}, our lifting theorems, and the Lean~4 library developed here. In~\cite{WP26a}, they extended constant-width $\Coh{k}$ completeness to coset $\CSP$s over arbitrary finite groups, again without invoking CFSG, while showing that only the trivial group admits a single width uniform across all primitive arities. In~\cite{WP26b}, they developed absorption and rectangularity reductions, and in~\cite{WP26c} they developed local-moment central lifting, applying Theorem~\ref{thm:nilpotent_pc}. Finally, in~\cite{PW26}, they extended our Lean~4 library and presented a resolution of \'O~Conghaile's Question~13~\cite{OC22} for every finite relational template admitting a weak near-unanimity polymorphism. Independently, Zhuk~\cite{Zhu26b} proved a stronger theorem, for all tractable templates.

\textbf{Open Problem 4.1 (Quantitative width bounds).} Our induction yields a finite constant width $k(\calF, r)$ depending on the group family and constraint arity (as do the arbitrary-group and general-template proofs~\cite{PW26,WP26a}), whereas the GitHub draft~\cite[Theorem~A]{Duv26} obtains explicit width $k \ge \max(3, r)$ on the restricted solvable subclass $\calC$ and~\cite{WP26a} rules out uniformity across all arities simultaneously. Determining the true dependence of the optimal cohomological width $k(G, r)$ on $r$ and group invariants such as Fitting height, chief length, or $|G|$ remains open.

\textbf{Conjecture 4.2 (Structural width bound at fixed arity).} \emph{For every fixed constraint arity $r \ge 1$, there exists a function $f_r$, growing at most polynomially in the Fitting height $h(G)$ and the maximum nilpotency class $c(G)$ of the Fitting quotients of $G$, such that cohomological $k$-consistency at width $k = f_r(h(G), c(G))$ decides $\CSP(\Coset(G, r))$ for every nontrivial finite solvable group $G$, independently of $|G|$ and the dimensions of its chief factors.}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

{\footnotesize\raggedright

}

\end{document}